\documentclass[a4paper, reqno, 11pt]{amsart}
\usepackage{color}
\makeatletter

\@addtoreset{equation}{section}
\makeatother
\usepackage{setspace}
\usepackage{xcolor}
\usepackage{here}
\usepackage{graphicx}
\usepackage{float}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\everymath{\displaystyle}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{latexsym}
\usepackage{amsthm}
\usepackage{mathtools}
\usepackage{mathrsfs}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage[hidelinks]{hyperref}
\newtheorem{Thm}{Theorem}[section]

\newtheorem{Lem}[Thm]{Lemma}
\newtheorem{Prop}[Thm]{Proposition}

\newtheorem{Cor}[Thm]{Corollary}

\theoremstyle{definition}

\newtheorem{Def}[Thm]{Definition}
\newtheorem{Rem}[Thm]{Remark}
\newtheorem{Exa}[Thm]{Example}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\Aff}{\mathbb A}
\newcommand{\HH}{\mathbb H}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\MLE}{\widehat\theta}
\newcommand{\MLEsc}{\widehat\sigma_{0}}
\newcommand{\Disk}{\mathbb D}
\newcommand{\Ster}{\mathcal S}

\newcommand{\OO}{\mathcal O}
\newcommand{\cycles}{\mathcal C}

\newcommand{\Par}{\mathcal P}
\newcommand{\Qbar}{\overline{\Q}}
\newcommand{\Kbar}{\overline{K}}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\Hom}{Hom}
\BeforeBeginEnvironment{Lem}{\Needspace{6\baselineskip}}
\BeforeBeginEnvironment{Prop}{\Needspace{6\baselineskip}}
\BeforeBeginEnvironment{Thm}{\Needspace{6\baselineskip}}
\BeforeBeginEnvironment{Cor}{\Needspace{6\baselineskip}}
\BeforeBeginEnvironment{Def}{\Needspace{6\baselineskip}}

\begin{document}

\begin{abstract}
Even within a fixed location--scale family, the existence of a formula
by radicals for the joint maximum likelihood estimator can depend on
the sample size.  For the Cauchy family, such formulas are known for
three or four distinct observations.  For every $n\ge5$, we prove that
the samples of $n$ distinct rational observations for which the
estimate cannot be
expressed by radicals over $\mathbb{Q}$ form a Zariski dense set.
This settles a conjecture from earlier joint work with Y.~Otobe.
The proof uses the Galois action on the two-cycles of a rational map
and Hilbert's irreducibility theorem.

For $n=5$, apart from a symmetric case solvable by radicals, we reduce
the problem to a sextic with six distinct real roots and give a rule
for choosing between the two middle roots.  For $n=6$, the estimate
is determined by the second and fourth roots of a quintic with five
distinct real roots.
The same threshold of five applies to estimation of scale
with known location and to the wrapped Cauchy family.
\end{abstract}

\title[]{Solvability by radicals in maximum likelihood estimation: The case of the Cauchy distribution}
\author{Kazuki Okamura}
\date{\today}
\address{Department of Mathematics, Faculty of Science, Shizuoka University, 836 Ohya, Suruga-ku, Shizuoka 422-8529, Japan}
\email{okamura.kazuki@shizuoka.ac.jp}
\maketitle
\raggedbottom

\section{Introduction and main result}\label{sec:introduction}

Maximum likelihood estimates (MLEs) are often computed numerically.  When no
explicit formula is known, a natural question is whether one exists
within a prescribed class of functions.  Here we consider formulas
obtained from the observations by arithmetic operations and extraction
of roots.  For the normal location--scale family, these operations
suffice to compute the joint estimate for every nonconstant sample,
regardless of its size.

Several results in algebraic statistics address the existence of
explicit formulas.  Duarte, Marigliano and Sturmfels
\cite{DuarteMariglianoSturmfels2021} characterized the discrete models
for which the maximum likelihood estimator is a rational function of
the cell counts.  For the binary four-cycle model, Geiger, Meek and
Sturmfels \cite[Proposition~3]{GeigerMeekSturmfels2006} exhibited
data for which a fitted cell count satisfies an irreducible quintic
with Galois group $S_5$ and hence cannot be expressed by radicals.
Drton and Richardson \cite[p.~907]{DrtonRichardson2008}
discuss a similar obstruction for a Gaussian covariance graph model.
For mixtures of two univariate normal distributions, Am\'endola, Drton
and Sturmfels \cite{AmendolaDrtonSturmfels2016} exhibited rational
samples for which every nontrivial critical point of the log-likelihood
has at least one transcendental coordinate.

The Cauchy family illustrates the distinction between numerical
computation and the existence of a formula.  When the scale is known,
the likelihood equation for the location may have several real roots
\cite{Barnett1966}.  Reeds \cite{Reeds1985} studied their asymptotic
number, and Bai and Fu \cite{BaiFu1987} showed that the global maximizer
is nevertheless asymptotically optimal in the sense of Bahadur.
For an approach based on order statistics, see Zhang \cite{Zhang2010}.
When both parameters are unknown, the estimate is usually computed
iteratively \cite{HaasBainAntle1970,Hinkley1978,OkamuraOtobe2022}.
The same is true of the wrapped Cauchy family \cite{KentTyler1988}.
Kato and McCullagh \cite[Sections~4.2 and~6]{KatoMcCullagh2020}
reported closed forms only for $n\le4$ on the circle and $n\le3$
on higher-dimensional spheres.

A question that appears to have received less attention is how
solvability by radicals varies with sample size in a fixed
location--scale family.  For joint estimation of Cauchy location and
scale with $n\ge3$ distinct observations, we show that a formula valid
for all such samples exists precisely for $n=3,4$.  We make the
pointwise meaning of this statement precise in
Definition~\ref{def:radicals} and Corollary~\ref{cor:closedform}.

Let $C(\mu,\sigma)$ denote the Cauchy distribution with density
\begin{equation}\label{eq:density}
 f(x;\mu,\sigma)=\frac{1}{\pi}
 \frac{\sigma}{(x-\mu)^2+\sigma^2},
 \qquad \mu\in\R,\quad \sigma>0.
\end{equation}
For distinct observations $x_1,\ldots,x_n$, $n\ge3$, write
\[
 \MLE(x_1,\ldots,x_n)=\widehat\mu+i\widehat\sigma\in\HH,
 \qquad \HH=\{z\in\C:\operatorname{Im}z>0\},
\]
for the joint maximum likelihood estimate.  Copas \cite{Copas1975}
proved unimodality of the likelihood for $n\ge3$, as also discussed in
\cite{Gabrielsen1982}.  The estimate is the unique fixed point in
$\HH$ of a rational map whose iterates converge to it from every
starting point in $\HH$ \cite[Theorem~11(i), (iii)]{OkamuraOtobe2022}.

Ferguson \cite{Ferguson1978} gave formulas for sample sizes three
and four.  McCullagh \cite[Section~2.1]{McCullagh1996} gave geometric
derivations of these formulas.  See also
\cite[Sections~4.1 and~4.2]{OkamuraOtobe2022}.
For $n=5,6,7$, \cite[Corollary~18]{OkamuraOtobe2022} rules out an
algebraic closed-form formula.  Its proof gives a rational sample
of each size for which the likelihood polynomial $R_n$ is irreducible
over $\Q$ and has non-solvable Galois group.  Immediately after the
proof, the same nonexistence result is conjectured for every $n\ge5$
\cite[p.~2585]{OkamuraOtobe2022}.
We prove this conjecture by a uniform argument for $n\ge7$ and independent
finite-field calculations for $n=5,6$.  In each case we obtain
a Zariski dense set of rational samples.

\begin{Def}\label{def:radicals}
A complex number $\alpha$ is \emph{expressible by radicals over $\Q$}
if there is a finite tower of fields inside $\C$,
\[
 \Q=F_0\subset F_1\subset\cdots\subset F_r,
 \qquad F_j=F_{j-1}(\beta_j),\quad
 \beta_j^{m_j}\in F_{j-1},\quad m_j\ge2,
\]
such that $\alpha\in F_r$.  Complex radicals are allowed.
\end{Def}

\begin{Thm}\label{thm:main}
For every integer $n\ge5$, the set of tuples
$\mathbf x\in\Q^n$ with distinct coordinates for which
$\MLE(\mathbf x)$ is not expressible by radicals over $\Q$
is Zariski dense in $\Aff^n_\Q$.
In particular, there are such samples with $x_1<\cdots<x_n$.
\end{Thm}

Thus the samples in question cannot all satisfy any nonzero polynomial
equation over $\Q$.  This still allows individual rational samples
with estimates expressible by radicals, as in the symmetric example
for $n=5$ in \cite[Remark~20]{OkamuraOtobe2022}.

For comparison with the preceding paper, put
\[
 D_n=\{(x_1,\ldots,x_n)\in\R^n:x_1<\cdots<x_n\}.
\]
Definition~16 of \cite{OkamuraOtobe2022} requires an algebraic closed-form
formula to agree with the MLE on $D_n$ and to take a value expressible by
radicals at every point of $D_n\cap\Q^n$.  Thus Theorem~\ref{thm:main}
immediately gives the following consequence, with precisely the
pointwise meaning of that definition.

\begin{Cor}\label{cor:closedform}
For every $n\ge5$, there is no algebraic closed-form formula for the joint
Cauchy maximum likelihood estimator in the sense of
\cite[Definition~16]{OkamuraOtobe2022}.
\end{Cor}

In Section~\ref{sec:preliminaries} we relate the likelihood equations
to the rational map
\begin{equation}\label{eq:q-intro}
 q_h(z)=z-n\frac{h(z)}{h'(z)},
 \qquad h(z)=\prod_{j=1}^n(z-x_j).
\end{equation}
The estimate satisfies $q_h(\MLE)=\overline{\MLE}$, so that it determines
the unordered two-cycle $\{\MLE,\overline{\MLE}\}$.
For a generic degree-$n$ polynomial $h$, the number of such cycles is
\begin{equation}\label{eq:N-intro}
 N=\frac{(n-1)(n-2)}{2}.
\end{equation}
In Section~\ref{sec:geometry} we prescribe two distinct cycles by four
linear conditions on the coefficients of $h$.  For \mbox{$n\ge7$},
Hermite interpolation gives their independence and leads to double
transitivity of the Galois group on the $N$ cycles.  For $n=6$,
a harmonic relation between cycles precludes double transitivity.

Adjoining the individual sample coordinates to the coefficient field
can change the Galois group.  Sections~\ref{grp:section}
and~\ref{sec:resolvent} show that the group on cycles remains transitive
and non-solvable over the sample field for every $n\ge5$.
Theorem~\ref{thm:generic-resolvent}
also gives an obstruction over $\C(x_1,\ldots,x_n)$, where arbitrary
complex constants are allowed.  In Section~\ref{sec:specialization}
we use Hilbert's irreducibility theorem over $\Q$ to obtain the
pointwise assertion of Theorem~\ref{thm:main}.

Section~\ref{sec:sextic} gives an explicit reduction for five
observations.  After a M\"obius transformation sends one observation
to infinity, the six cycles are distinguished by their midpoints
unless the four finite observations are symmetric about their mean.
Theorem~\ref{thm:five-sextic} identifies the required midpoint as the
third or fourth root of a sextic in increasing order and gives a
separate formula in the symmetric case.
Example~\ref{exa:five-galois} exhibits a rational sample for which
the sextic has Galois group $S_6$.
The degree alone does not decide solvability by radicals.  For
comparison, Hauenstein, Rodriguez and Sturmfels
\cite[Proposition~1]{HauensteinRodriguezSturmfels2014} showed that in
their model of symmetric $3\times3$ matrices of rank two, all six
critical points of the likelihood function are expressible by
radicals in the data.  For six Cauchy observations,
Theorem~\ref{thm:six-quintic} recovers the estimate from two roots of
a quintic by identifying the ten cycles with the ten pairs of
roots.  These cycles form a Petersen graph under the harmonic relation.

Section~\ref{sec:scale} treats the one-parameter scale family
$C(0,\sigma)$ with the same tools.  The estimate exists and is unique if and only if
fewer than half of the observations vanish.  In that case its square
is the unique positive root of an explicit polynomial of degree $n$.
The estimate is expressible by radicals for every such rational sample
when $n\le4$,
but not for suitable rational samples when $n\ge5$
(Theorem~\ref{thm:scale-main}).  The descent to the sample field is
elementary in that case.  For samples symmetric about zero, the
corresponding threshold for joint estimation is ten.

Section~\ref{sec:circle} transfers the results to the circle by
stereographic projection.  Section~\ref{sec:comparison} relates the
cycle group to the Galois group of the likelihood polynomial and
discusses the problem in higher dimensions.

\section{Likelihood equations and field theory}
\label{sec:preliminaries}

\subsection{The likelihood equation as a two-cycle condition}

For a fixed distinct real sample, define the monic polynomial $h$ and the
map $q_h$ by \eqref{eq:q-intro}.  Our polynomial $h$ differs from that
in \cite[equation~(4)]{OkamuraOtobe2022} by the factor $(-1)^n$,
which leaves $h/h'$ unchanged.  The following lemma restates
\cite[equation~(8)]{OkamuraOtobe2022} in terms of two-cycles.

\begin{Lem}\label{lem:likelihood-cycle}
For distinct real observations and $n\ge3$, the joint maximum likelihood
estimate satisfies
\begin{equation}\label{eq:mle-cycle}
 q_h(\MLE)=\overline{\MLE},\qquad
 q_h(\overline{\MLE})=\MLE.
\end{equation}
In particular, it belongs to a cycle of exact period two.
\end{Lem}

\begin{proof}
The log-likelihood, up to a constant independent of the parameters, is
\[
 \ell(\mu,\sigma)
 =n\log\sigma-\sum_{j=1}^n
       \log\bigl((x_j-\mu)^2+\sigma^2\bigr).
\]
Its two first-order equations are
\begin{equation}\label{eq:scores}
 \sum_{j=1}^n\frac{x_j-\mu}{(x_j-\mu)^2+\sigma^2}=0,
 \qquad
 \sum_{j=1}^n\frac{\sigma^2}{(x_j-\mu)^2+\sigma^2}
       =\frac n2.
\end{equation}
Writing $\theta=\mu+i\sigma$, these equations give
\[
 \frac{h'(\theta)}{h(\theta)}
 =\sum_{j=1}^n\frac{1}{\theta-x_j}
 =-\frac{ni}{2\sigma}
 =\frac{n}{\theta-\overline\theta}.
\]
Consequently $q_h(\theta)=\overline\theta$.  The MLE is an interior
maximizer and satisfies \eqref{eq:scores}.  All zeros of $h'$ are real
by Rolle's theorem, so the displayed expressions are defined at the MLE.
The coefficients of $q_h$ are real; conjugating its first identity yields
the second.  Finally, $\MLE\ne\overline{\MLE}$ since
$\operatorname{Im}\MLE>0$.
\end{proof}

\begin{Rem}\label{rem:mccullagh-form}
Writing $(x_j-\theta)/(x_j-\overline\theta)
=1+(\overline\theta-\theta)/(x_j-\overline\theta)$ and summing over $j$
shows that
\[
 \sum_{j=1}^n\frac{x_j-\theta}{x_j-\overline\theta}=0
 \qquad\text{if and only if}\qquad
 q_h(\overline\theta)=\theta .
\]
Thus \eqref{eq:mle-cycle} is the likelihood equation in the form given
by McCullagh \cite{McCullagh1992}, \cite[Section~2.5]{McCullagh1996}:
the images of the observations under the M\"obius transformation
$x\mapsto(x-\theta)/(x-\overline\theta)$, which sends $\theta$ to $0$
and the real line to the unit circle, have centroid zero.
\end{Rem}

\subsection{Radicals and normal closures}

We will need a statement about a single algebraic number, rather than a
formula for all roots of a polynomial.  We include the field-theoretic
argument to make this distinction explicit.  A finite group is
\emph{solvable} if its derived series, obtained by repeatedly taking the
commutator subgroup, eventually reaches the trivial group.

\begin{Lem}\label{lem:radical-normal-closure}
If an algebraic number $\alpha$ is expressible by radicals over $\Q$,
then the Galois group of the normal closure of $\Q(\alpha)/\Q$ is
solvable.  In particular, no root of an irreducible polynomial over $\Q$
with a non-solvable Galois group is expressible by radicals over $\Q$.
\end{Lem}

\begin{proof}
The assertion is immediate if $\alpha\in\Q$.  Otherwise choose a
radical tower with $r\ge1$ as in Definition~\ref{def:radicals}, and write
$b_j=\beta_j^{m_j}\in F_{j-1}$.  Put $m=\lcm(m_1,\ldots,m_r)$ and
$M_0=\Q(\zeta_m)$, where $\zeta_m$ is a primitive $m$th root of unity.
The extension $M_0/\Q$ is Galois with an abelian group.

Suppose inductively that $M_{j-1}/\Q$ is finite Galois with a solvable
group and that $F_{j-1}\subset M_{j-1}$.  Define $M_j$ by adjoining to
$M_{j-1}$ all roots of
\[
 X^{m_j}-\tau(b_j),\qquad
 \tau\in\Gal(M_{j-1}/\Q).
\]
Then $M_j/\Q$ is Galois: every $\Q$-embedding permutes this collection
of polynomials and their roots.  Since $M_{j-1}$ contains all $m_j$th
roots of unity, an automorphism of $M_j/M_{j-1}$ multiplies each chosen
radical by such a root of unity.  Its Galois group therefore embeds in a
finite product of cyclic groups and is abelian.  The exact sequence
\[
 1\longrightarrow\Gal(M_j/M_{j-1})
 \longrightarrow\Gal(M_j/\Q)
 \longrightarrow\Gal(M_{j-1}/\Q)
 \longrightarrow1
\]
shows that $\Gal(M_j/\Q)$ is solvable.  Also $F_j\subset M_j$.

Thus $\alpha$ lies in a finite solvable Galois extension $M_r/\Q$.
The normal closure of $\Q(\alpha)/\Q$ is a Galois subextension of
$M_r/\Q$, so its group is a quotient of a solvable group and is
solvable.  If $\alpha$ is a root of an irreducible polynomial, this normal
closure is its splitting field, proving the last assertion.
\end{proof}

\subsection{The coefficient field and the sample field}

Until the specialization step, let $x_1,\ldots,x_n$ be algebraically
independent indeterminates over $\Q$.  Set
\begin{equation}\label{eq:generic-fields}
 \begin{gathered}
 L=\Q(x_1,\ldots,x_n),\qquad
 K=\Q(a_0,\ldots,a_{n-1}),\\
 h(z)=\prod_{j=1}^n(z-x_j)
     =z^n+a_{n-1}z^{n-1}+\cdots+a_0.
 \end{gathered}
\end{equation}
The coefficients $a_i$ are, up to signs, the elementary symmetric
functions of the $x_j$.

\begin{Lem}\label{lem:generic-Sn}
The field $L$ is the splitting field of $h$ over $K$, and
\[
 \Gal(L/K)=S_n.
\]
Moreover, $a_0,\ldots,a_{n-1}$ are algebraically independent over $\Q$.
\end{Lem}

\begin{proof}
Each permutation of the independent variables $x_j$ induces a distinct
$K$-automorphism of $L$.  Conversely, every $K$-automorphism permutes the
roots of $h$, so there are no other automorphisms.  Since $h$ is separable
and $L$ is generated by its roots, $L/K$ is finite Galois with the stated
group.  Its finiteness also shows that $K$ has transcendence degree $n$.
It is generated by the $n$ elements $a_0,\ldots,a_{n-1}$, which must
therefore be algebraically independent.
\end{proof}

\begin{Rem}\label{rem:base-extension}
Passing from $K$ to $L$ is essential.  The observed values, rather than
only their elementary symmetric functions, are available to a formula
for the estimator.  A polynomial that has a non-solvable Galois group
over $K$ can acquire a smaller, possibly solvable, group over $L$.
The proof below explicitly excludes this possibility for the two-cycle
extension.
\end{Rem}

\section{Two-cycles and the generic permutation group}
\label{sec:geometry}

We use parameter spaces to keep track of algebraic solutions as the
coefficients vary.  Restricting to a nonempty Zariski open subset amounts
to requiring finitely many nonzero polynomials in the parameters not to
vanish.  The exact two-periodic points will be the roots of a single
monic polynomial whose coefficients are regular functions on such an open
subset, and Lemma~\ref{geom:components-orbits} translates the
irreducibility of the resulting varieties into transitivity of the
Galois action.  

Throughout this section $n\ge3$ unless otherwise indicated.  Put
\begin{equation}\label{geom:number-cycles}
 d:=n-1,\qquad N:=\frac{d(d-1)}{2}
                =\frac{(n-1)(n-2)}{2}.
\end{equation}
The letter $X$ denotes an indeterminate, and $h(z)$ denotes the value of
a polynomial $h$ at a point $z$.  For a variety over $\Q$, such as the
spaces $\Par$, $U$, $B_2$, $I_1$ below, and a field $k\supseteq\Q$, we
write $\Par(k)$, $U(k)$, and so on, for the set of $k$-valued points.
When $k$ is algebraically closed, this set carries the Zariski topology,
and irreducibility of its subsets refers to this topology.  We use only
the following facts: a nonempty open subset of an irreducible space is
irreducible and dense; the image of an irreducible space under a
continuous map is irreducible; a product of two irreducible varieties
over an algebraically closed field is irreducible; and a space covered
by irreducible open subsets, any two of which intersect, is irreducible.

We use the full projective space of coefficients.  This is useful because
the cycle conditions are homogeneous linear conditions on all the
coefficients, including the leading coefficient.  Set
\[
 V_n:=\Q[X]_{\leq n},\qquad
 \Par:=\PP(V_n)\simeq\PP^n_{\Q}.
\]
Write a point of $\Par$ as $[h]$, where
\[
 h(X)=a_nX^n+\cdots+a_1X+a_0,
 \qquad
 H(Z,T)=\sum_{j=0}^n a_jZ^jT^{n-j}.
\]
Let $\Par^\circ\subset\Par$ be the open subset on which $a_n\ne0$ and
$h$ has no repeated root.  For $[h]\in\Par^\circ$, define
\begin{equation}\label{geom:rational-map}
 q_h(z):=z-\frac{nh(z)}{h'(z)}.
\end{equation}
Its homogeneous expression is
\begin{equation}\label{geom:homogeneous-map}
 q_h([Z:T])=[-H_T(Z,T):H_Z(Z,T)].
\end{equation}
Indeed, Euler's identity gives
$ZH_Z+TH_T=nH$.  The two forms in \eqref{geom:homogeneous-map} have no
common zero: a common zero would, by Euler's identity, be a repeated
projective root of $H$.  Thus $q_h$ is a morphism of $\PP^1$ of degree
$d$, and these morphisms form an algebraic family over $\Par^\circ$.
Since $H_T(1,0)=a_{n-1}$ and $H_Z(1,0)=na_n$, the point
$q_h(\infty)=[-a_{n-1}:na_n]$ is finite.

An \emph{exact two-cycle} of $q_h$ is an unordered pair $\{z,w\}$ of
distinct points of $\PP^1$ such that $q_h(z)=w$ and $q_h(w)=z$.

Put $P_1:=-H_T$, $Q_1:=H_Z$, and
\begin{equation}\label{geom:fixed-point-form}
 P_2:=P_1(P_1,Q_1),\quad
 Q_2:=Q_1(P_1,Q_1),\quad
 F:=ZQ_2-TP_2.
\end{equation}
Then $q_h^2=[P_2:Q_2]$, and the forms $P_2$ and $Q_2$ have degree $d^2$
and no common zero: at a common zero $(z_0,t_0)\ne(0,0)$, the pair
$(P_1(z_0,t_0),Q_1(z_0,t_0))$ would be a common zero of $P_1$ and $Q_1$,
hence equal to $(0,0)$, which is impossible.  Thus $F$ is a form of
degree $d^2+1$ whose zeros in $\PP^1$ are exactly the fixed points of
$q_h^2$.  The coefficients of $P_2$, $Q_2$ and $F$ are polynomials in
$a_0,\ldots,a_n$.  Put
\begin{equation}\label{geom:affine-fixed-point}
 \Phi(X):=F(X,1),\qquad
 \lambda:=F(1,0)=Q_2(1,0).
\end{equation}
Thus $\Phi$ is a polynomial of degree at most $d^2+1$ in $X$, with
coefficient $\lambda$ of $X^{d^2+1}$, whose roots are the finite fixed
points of $q_h^2$.  Since $q_h^2(\infty)=[P_2(1,0):Q_2(1,0)]$ and
$P_2,Q_2$ do not vanish simultaneously, $\lambda\ne0$ exactly when
$\infty$ is not a fixed point of $q_h^2$.

From now on we work on the affine chart $\{a_n=1\}\simeq\Aff^n_\Q$ of
$\Par$, with coordinates $a_0,\ldots,a_{n-1}$.  On this chart $h$ is
monic, and the function field of $\Par$ is the field
$K=\Q(a_0,\ldots,a_{n-1})$ of \eqref{eq:generic-fields}.  For a
principal open subset $U=\{\eta\ne0\}$ of this chart, with
$\eta\in\Q[a_0,\ldots,a_{n-1}]$ nonzero, the ring of regular functions is
\[
 \OO(U)=\Q[a_0,\ldots,a_{n-1}][1/\eta].
\]
It is a localization of a unique factorization domain, hence integrally
closed in its fraction field $K$, and a regular function on $U$ without
zeros on $U(\Qbar)$ is a unit of $\OO(U)$, by Hilbert's Nullstellensatz.
For $f\in\OO(U)[X]$, a field $k\supseteq\Q$ and a point $[h]\in U(k)$,
we write $f_h\in k[X]$ for the polynomial obtained by evaluating the
coefficients of $f$ at $[h]$.  The notations $h$, $\Phi_h$, $\lambda_h$
for a specific point $[h]$ agree with this convention.

\begin{Lem}\label{geom:good-open}
There is a nonzero polynomial $\eta\in\Q[a_0,\ldots,a_{n-1}]$ such that
the principal open subset $U:=\{\eta\ne0\}$ of the chart $\{a_n=1\}$ is
contained in $\Par^\circ$ and has the following properties for every
algebraically closed field $k\supseteq\Q$ and every $[h]\in U(k)$:
\begin{enumerate}
\item $\Phi_h$ has degree $d^2+1$ and has no repeated root;
\item $q_h$ has exactly $N$ exact two-cycles, all their points are
finite, these points are precisely the roots of $\Phi_h$ that are not
roots of $h$, and $h'$ does not vanish at any of them.
\end{enumerate}
Moreover, $\lambda$ is a unit of $\OO(U)$, and there is a unique monic
polynomial $\Psi\in\OO(U)[X]$ of degree $2N$ such that
\begin{equation}\label{geom:psi-factorization}
 \Phi=\lambda\,h\,\Psi\qquad\text{in }\OO(U)[X].
\end{equation}
For every algebraically closed field $k\supseteq\Q$ and every
$[h]\in U(k)$, the polynomial $\Psi_h$ has $2N$ distinct roots, namely
the exact two-periodic points of $q_h$.
\end{Lem}

\begin{proof}
Let $\delta\in\Q[a_0,\ldots,a_{n-1}]$ be the discriminant of $h$, and let
$D\in\Q[a_0,\ldots,a_{n-1}]$ be the discriminant of the binary form $F$
of degree $d^2+1$; the latter vanishes at $[h]$ exactly when $F_h$ has a
multiple zero in $\PP^1(k)$.  Put $\eta:=\delta D\lambda$.

We check that each factor is a nonzero polynomial.  The polynomial
$X^n-1$ is squarefree, so $\delta\ne0$.  At $h=X^n-1$ we have
$H=Z^n-T^n$, $P_1=nT^d$ and $Q_1=nZ^d$, hence
$P_2=n^{d+1}Z^{d^2}$, $Q_2=n^{d+1}T^{d^2}$ and
\[
 F_h=n^{d+1}\bigl(ZT^{d^2}-TZ^{d^2}\bigr)
    =n^{d+1}ZT\bigl(T^{d^2-1}-Z^{d^2-1}\bigr),
\]
which has $d^2+1$ distinct zeros in $\PP^1$; so $D\ne0$.  The polynomial
$X^n+X$ is squarefree, and for $h=X^n+X$,
\[
 q_h(z)=\frac{(1-n)z}{nz^{n-1}+1},\qquad
 q_h(\infty)=q_h(0)=0;
\]
thus $\infty$ is not a fixed point of $q_h^2$, and $\lambda\ne0$.
Since $\Q[a_0,\ldots,a_{n-1}]$ is an integral domain, $\eta\ne0$.

Let $k$ and $[h]\in U(k)$ be as in the statement.  Since
$\delta_h\ne0$, $[h]\in\Par^\circ$.  Since $D_h\ne0$ and
$\lambda_h\ne0$, the form $F_h$ has $d^2+1$ distinct zeros in
$\PP^1(k)$, none of which is $\infty$; these are the roots of $\Phi_h$,
which has degree $d^2+1$.  This proves (1).

For (2), observe first that the fixed points of $q_h$ in $\PP^1(k)$ are
exactly the $n$ roots of $h$: for a finite $z$ with $h'(z)\ne0$ we have
$q_h(z)=z$ if and only if $h(z)=0$; if $h'(z)=0$, then $h(z)\ne0$ by
squarefreeness and $q_h(z)=\infty\ne z$; and $q_h(\infty)\ne\infty$.
These $n$ points are fixed by $q_h^2$.  Each of the remaining
\[
 d^2+1-n=d(d-1)=2N
\]
fixed points of $q_h^2$ has exact period two, and $q_h$ permutes these
$2N$ points without fixed points.  Hence $q_h$ has exactly $N$ exact
two-cycles, all their points are finite, and they are the roots of
$\Phi_h$ other than the roots of $h$.  If $\zeta$ is such a point and
$h'(\zeta)=0$, then $h(\zeta)\ne0$ and $q_h(\zeta)=\infty$,
contradicting the finiteness of the two-periodic point $q_h(\zeta)$.

Finally, $\lambda$ divides $\eta$ in $\Q[a_0,\ldots,a_{n-1}]$, hence is
a unit of $\OO(U)$, and $\lambda^{-1}\Phi\in\OO(U)[X]$ is monic of
degree $d^2+1$.  Division by the monic polynomial $h\in\OO(U)[X]$ gives
\[
 \lambda^{-1}\Phi=h\Psi+\varepsilon,
 \qquad \Psi,\varepsilon\in\OO(U)[X],\quad \deg\varepsilon<n.
\]
Let $\Kbar$ be an algebraic closure of $K$.  The generic polynomial
$h$ of \eqref{eq:generic-fields} satisfies $\eta(a_0,\ldots,a_{n-1})\ne0$,
because $\eta\ne0$ and the $a_i$ are algebraically independent
(Lemma~\ref{lem:generic-Sn}); thus $[h]\in U(K)\subseteq U(\Kbar)$, and
(1) and (2) apply to it with $k=\Kbar$.  The $n$ distinct roots of $h$ in
$\Kbar$ are roots of $\Phi$, hence of $\varepsilon$, so $\varepsilon=0$
and \eqref{geom:psi-factorization} holds.  The polynomial $\Psi$ is
monic of degree $d^2+1-n=2N$, and it is unique because $\OO(U)[X]$ is an
integral domain.  For $k$ and $[h]\in U(k)$ as in the statement,
\eqref{geom:psi-factorization} specializes to
$\Phi_h=\lambda_hh\Psi_h$; by (1) and (2), the roots of $\Psi_h$ are the
roots of $\Phi_h$ other than the roots of $h$, each of multiplicity one,
and these are the exact two-periodic points of $q_h$.
\end{proof}

Since all the cycle points over $U$ are finite, an unordered pair
$\{z,w\}$ is equivalently specified by
\begin{equation}\label{geom:cycle-coordinates}
 s=z+w,\qquad p=zw.
\end{equation}
The two points are recovered as the roots of $X^2-sX+p$.  Thus these
two coordinates distinguish all cycles, without any assertion that
one of the coordinates alone does so.

\begin{Lem}\label{geom:linear-conditions}
Let $k$ be an algebraically closed field of characteristic zero.
\begin{enumerate}
\item If $z,w\in k$ are distinct and $n\geq3$, the two linear
functionals on $k[X]_{\leq n}$ given by
\begin{equation}\label{geom:two-linear-conditions}
 h\longmapsto(z-w)h'(z)-nh(z),\qquad
 h\longmapsto(w-z)h'(w)-nh(w)
\end{equation}
are linearly independent.
\item If $z,w,u,v\in k$ are pairwise distinct and $n\geq7$, the four
linear functionals obtained by using the pairs $(z,w)$ and $(u,v)$
in \eqref{geom:two-linear-conditions} are linearly independent.
\end{enumerate}
\end{Lem}

\begin{proof}
For distinct points $t_1,\ldots,t_r\in k$, Hermite interpolation says
that the map
\[
 k[X]_{\leq 2r-1}\longrightarrow k^{2r},\qquad
 h\longmapsto\bigl(h(t_i),h'(t_i)\bigr)_{i=1}^r
\]
is an isomorphism.  It is enough to prove injectivity: a polynomial
in its kernel is divisible by
$\prod_{i=1}^r(X-t_i)^2$, of degree $2r$, and must therefore be zero.
The source and target have equal dimension.

For $r=2$, the value and first derivative at each of $z,w$ can
therefore be prescribed independently.  Each functional in
\eqref{geom:two-linear-conditions} is a nonzero functional of the jet
at just one of these two points.  This proves the first assertion.
For $r=4$, prescribe the four jets independently using polynomials
of degree at most seven.  The same argument proves the second
assertion.  The assertions for larger $n$ follow by inclusion of
these polynomial spaces into $k[X]_{\leq n}$.
\end{proof}

The following lemma is the link between incidence varieties and Galois orbits.  Its first part is a statement about minimal prime ideals;
its second part is Galois theory of finite products of fields.

\begin{Lem}\label{geom:components-orbits}
Let $R$ be an integral domain with fraction field $K_0$, let
$\overline{K_0}$ be an algebraic closure of $K_0$, and let $\Lambda$ be a
commutative $R$-algebra which is torsion-free as an $R$-module and such
that $\Lambda\otimes_RK_0$ is isomorphic to a finite product
$K_1\times\cdots\times K_r$ of finite extension fields of $K_0$.
\begin{enumerate}
\item $\Spec\Lambda$ has exactly $r$ irreducible components.
\item The group $\Gal(\overline{K_0}/K_0)$ acts on the finite set
$\Hom_{K_0}(\Lambda\otimes_RK_0,\overline{K_0})$ with exactly $r$
orbits, and the orbit attached to $K_i$ consists of the homomorphisms
which factor through the projection onto $K_i$.
\end{enumerate}
\end{Lem}

\begin{proof}
The irreducible components of $\Spec\Lambda$ are the closures of the
minimal prime ideals of $\Lambda$, so (1) asserts that $\Lambda$ has
exactly $r$ minimal primes.  Every element $x$ of a minimal prime
$\mathfrak p$ of $\Lambda$ is a zero-divisor: in the localization
$\Lambda_{\mathfrak p}$ the ideal $\mathfrak p\Lambda_{\mathfrak p}$ is
the only prime ideal, hence equals the nilradical, so $x^ks=0$ for some
$k\ge1$ and some $s\in\Lambda\setminus\mathfrak p$; if $k$ is minimal,
then $x\cdot x^{k-1}s=0$ with $x^{k-1}s\ne0$.  Since $\Lambda$ is
torsion-free, no nonzero element of $R$ is a zero-divisor on $\Lambda$.
Hence $\mathfrak p\cap R=0$ for every minimal prime $\mathfrak p$.
Let $S=R\setminus\{0\}$, so that $\Lambda\otimes_RK_0=S^{-1}\Lambda$.
The map $\mathfrak q\mapsto\mathfrak q\cap\Lambda$ is an
inclusion-preserving bijection from the prime ideals of $S^{-1}\Lambda$
onto the prime ideals of $\Lambda$ disjoint from $S$, and all minimal
primes of $\Lambda$ are disjoint from $S$.  It follows that this
bijection restricts to a bijection between the minimal primes of
$S^{-1}\Lambda$ and those of $\Lambda$.  Finally,
$K_1\times\cdots\times K_r$ has exactly $r$ prime ideals, namely the
kernels of the $r$ projections, and all of them are minimal.  This
proves (1).

For (2), a $K_0$-algebra homomorphism from $K_1\times\cdots\times K_r$
to the field $\overline{K_0}$ sends all but one of the $r$ orthogonal
idempotents to zero, so it is induced by a $K_0$-embedding of exactly one
factor $K_i$.  Thus $\Hom_{K_0}(\Lambda\otimes_RK_0,\overline{K_0})$ is
the disjoint union of the sets $\Hom_{K_0}(K_i,\overline{K_0})$, each of
which is nonempty, because $K_i/K_0$ is finite, and stable under
$\Gal(\overline{K_0}/K_0)$.  The group acts transitively on each of
them: if $\sigma,\tau\colon K_i\to\overline{K_0}$ are two
$K_0$-embeddings, the isomorphism
$\tau\circ\sigma^{-1}\colon\sigma(K_i)\to\tau(K_i)$ extends to a
$K_0$-automorphism of $\overline{K_0}$.
\end{proof}

We apply Lemma~\ref{geom:components-orbits} to finitely generated
algebras over $\Qbar$.  If $\Lambda$ is a finitely generated
$\Qbar$-algebra, then, by Hilbert's Nullstellensatz, the closed points of
$\Spec\Lambda$ are the elements of $\Hom_{\Qbar}(\Lambda,\Qbar)$, and
every closed subset of $\Spec\Lambda$ is the closure of its closed
points.  Hence $Z\mapsto Z\cap\Hom_{\Qbar}(\Lambda,\Qbar)$ is a bijection
from the closed subsets of $\Spec\Lambda$ onto the closed subsets of
$\Hom_{\Qbar}(\Lambda,\Qbar)$ which preserves inclusions and finite
unions.  Consequently $\Spec\Lambda$ is irreducible if and only if
$\Hom_{\Qbar}(\Lambda,\Qbar)$, with its Zariski topology, is irreducible.
When $\Lambda=\Qbar[a_0,\ldots,a_{n-1}][1/\eta][X_1,\ldots,X_m]/I$ for an
ideal $I$, the set $\Hom_{\Qbar}(\Lambda,\Qbar)$ is the subset of
$U(\Qbar)\times\Aff^m(\Qbar)$ cut out by $I$, with the induced Zariski
topology; for the localization of such a $\Lambda$ at one of its
elements $\ell$, it is the open subset where $\ell\ne0$.

\begin{Prop}\label{geom:double-transitivity}
Let $E$ be the field generated over $K$ by the coordinates
\eqref{geom:cycle-coordinates} of all the $N$ exact two-cycles of the
map $q_h$ attached to the generic polynomial $h$ of
\eqref{eq:generic-fields}.  Then $E/K$ is a finite Galois extension,
and its Galois group
\[
 G:=\Gal(E/K)
\]
acts faithfully and transitively on the $N$ cycles.  For $n\ge7$
the action is doubly transitive.
\end{Prop}

\begin{proof}
Let $\Qbar$ be an algebraic closure of $\Q$, let $U$, $\eta$ and $\Psi$
be as in Lemma~\ref{geom:good-open}, and put
\[
 R:=\Qbar[a_0,\ldots,a_{n-1}][1/\eta]=\OO(U)\otimes_\Q\Qbar,
 \qquad
 K':=\Qbar(a_0,\ldots,a_{n-1}).
\]
Then $K\subset K'$.  We fix an algebraic closure $\Kbar$ of $K'$; it is
also an algebraic closure of $K$.  Since $\Gal(\Kbar/K')$ is a subgroup
of $\Gal(\Kbar/K)$, every orbit of $\Gal(\Kbar/K)$ on a set on which
both groups act is a union of orbits of $\Gal(\Kbar/K')$.  It therefore
suffices to prove the transitivity statements for $\Gal(\Kbar/K')$.
All incidence varieties below are defined over $\Q$, and we consider their
$\Qbar$-points.

The generic polynomial $h$ of \eqref{eq:generic-fields} satisfies
$\eta(a_0,\ldots,a_{n-1})\ne0$ in $K$, because $\eta\ne0$ and the
$a_i$ are algebraically independent; hence $[h]\in U(\Kbar)$, and
Lemma~\ref{geom:good-open} applies to it with $k=\Kbar$.

\emph{One cycle.}
Let
\[
 B_2:=\{(z,w)\in\mathbb A^2:z\ne w\}.
\]
Consider the incidence variety $I_1\subset \Par\times B_2$ defined by
\begin{equation}\label{geom:one-cycle-incidence}
 (z-w)h'(z)-nh(z)=0,\qquad
 (w-z)h'(w)-nh(w)=0.
\end{equation}
For fixed $(z,w)$, these are two linear equations in the coordinates
$a_0,\ldots,a_n$ of $h$, whose coefficients are polynomials in $z,w$.
By Lemma~\ref{geom:linear-conditions}, the $2\times(n+1)$ coefficient
matrix has rank two at every point of $B_2(\Qbar)$.  For a pair $J$ of
column indices, let $B_{2,J}\subseteq B_2$ be the open subset on which
the $2\times2$ minor with columns $J$ is invertible; the nonempty ones
among these open subsets cover $B_2$.  Over $B_{2,J}$, Cramer's rule
expresses the two coordinates indexed by $J$ as linear forms in the
remaining $n-1$ coordinates, with coefficients regular on $B_{2,J}$,
and a nonzero solution has a nonzero vector of remaining coordinates.
Hence the part of $I_1$ lying over $B_{2,J}$ is isomorphic to
$B_{2,J}\times\PP^{n-2}$, which is irreducible.  These open subsets of
$I_1$ are irreducible, and any two of them intersect, because $B_2$ is
irreducible and all fibers are nonempty; therefore $I_1(\Qbar)$ is
irreducible.

Put $\Lambda:=R[X]/(\Psi)$.  It is a free $R$-module of rank $2N$, and
\[
 \Lambda\otimes_RK'=K'[X]/(\Psi)
\]
is a finite product of finite extension fields of $K'$, because the
discriminant of $\Psi$ is an element of $\OO(U)$ which does not vanish
at any point of $U(\Qbar)$, so that $\Psi$ is separable over $K'$.
The $K'$-algebra homomorphisms $K'[X]/(\Psi)\to\Kbar$ correspond to the
roots of $\Psi$ in $\Kbar$, which are the $2N$ exact two-periodic points
of the generic map $q_h$, and the $\Qbar$-points of $\Spec\Lambda$ are
the pairs $([h],\zeta)$ with $[h]\in U(\Qbar)$ and $\zeta$ an exact
two-periodic point of $q_h$.

Write $I_{1,U}:=I_1\cap(U\times B_2)$.  When $[h]\in U(\Qbar)$, a
solution of \eqref{geom:one-cycle-incidence} cannot satisfy $h'(z)=0$:
otherwise the first equation would give $h(z)=0$, contrary to
squarefreeness.  Likewise $h'(w)\ne0$.  The two equations are
therefore exactly $q_h(z)=w$ and $q_h(w)=z$, and since $z\ne w$, the
point $z$ is an exact two-periodic point with $w=q_h(z)$.
Consequently the projection $([h],z,w)\mapsto([h],z)$ maps
$I_{1,U}(\Qbar)$ bijectively onto $\Hom_{\Qbar}(\Lambda,\Qbar)$.  This
map is continuous for the Zariski topologies, being the restriction of
the projection $\Par\times\Aff^2\to\Par\times\Aff^1$.  The set
$I_{1,U}(\Qbar)$ is open in $I_1(\Qbar)$, and it is nonempty because
every $[h]\in U(\Qbar)$ has $N\ge1$ exact two-cycles; hence it is
irreducible.  Therefore $\Hom_{\Qbar}(\Lambda,\Qbar)$ is irreducible,
and so is $\Spec\Lambda$.
By Lemma~\ref{geom:components-orbits}, $K'[X]/(\Psi)$ is a field, and
$\Gal(\Kbar/K')$ acts transitively on the roots of $\Psi$.  As $q_h$ has
coefficients in $K$ and $h'$ does not vanish at the roots of $\Psi$,
every $\sigma\in\Gal(\Kbar/K)$ satisfies
$\sigma(q_h(\zeta))=q_h(\sigma(\zeta))$ at these roots; thus $\sigma$
permutes the exact two-cycles, and transitivity on the roots implies
transitivity on the cycles.

\emph{Two cycles.}
Here we assume $n\ge7$.  Let
\[
 B_4:=\{(z,w,u,v)\in\mathbb A^4:
                    z,w,u,v\text{ are pairwise distinct}\}.
\]
Let $I_2\subset \Par\times B_4$ be defined by
\begin{align}
 (z-w)h'(z)-nh(z)&=0,&
 (w-z)h'(w)-nh(w)&=0,\label{geom:two-cycle-incidence}\\
 (u-v)h'(u)-nh(u)&=0,&
 (v-u)h'(v)-nh(v)&=0.\notag
\end{align}
By the second part of Lemma~\ref{geom:linear-conditions}, the
$4\times(n+1)$ coefficient matrix of these equations has rank four at
every point of $B_4(\Qbar)$.  The argument given for $I_1$, with
$4\times4$ minors and with $\PP^{n-4}$ in place of $\PP^{n-2}$, shows
that $I_2(\Qbar)$ is irreducible.

Put $\Lambda^{(2)}:=R[X_1,X_2]/(\Psi(X_1),\Psi(X_2))$,
\[
 \ell:=(X_2-X_1)\bigl(X_2h'(X_1)-X_1h'(X_1)+nh(X_1)\bigr)
      \in\Lambda^{(2)},
 \qquad
 \Lambda^{(2)}_\ell:=\Lambda^{(2)}[1/\ell].
\]
The $R$-module $\Lambda^{(2)}$ is free, so its localization
$\Lambda^{(2)}_\ell$ is torsion-free.  Moreover
$K_1:=K'[X_1]/(\Psi)$ is a field by the first part of the proof, and
$\Psi$ remains separable over $K_1$; hence
\[
 \Lambda^{(2)}\otimes_RK'\simeq K_1[X_2]/(\Psi)
\]
is a finite product of finite extension fields of $K'$, and so is its
localization $\Lambda^{(2)}_\ell\otimes_RK'$, which is the product of
those factors in which $\ell$ is nonzero.  The $K'$-algebra
homomorphisms $\Lambda^{(2)}_\ell\otimes_RK'\to\Kbar$ correspond to the
pairs $(\zeta_1,\zeta_2)$ of roots of $\Psi$ with
$\ell(\zeta_1,\zeta_2)\ne0$.  Since $h'(\zeta_1)\ne0$, the condition
$\ell(\zeta_1,\zeta_2)\ne0$ means $\zeta_2\ne\zeta_1$ and
$\zeta_2\ne q_h(\zeta_1)$, that is, $\zeta_1$ and $\zeta_2$ lie in
distinct cycles.  The same description applies to the $\Qbar$-points
$([h],\zeta_1,\zeta_2)$ of $\Spec\Lambda^{(2)}_\ell$.

Restricting to $U$, the equations in
\eqref{geom:two-cycle-incidence} specify an ordered pair of distinct
exact two-cycles, with an ordering of the two points in each cycle.
Conversely, distinct two-cycles cannot have a common point, since
each point has a unique image under $q_h$.  Thus the projection
$([h],z,w,u,v)\mapsto([h],z,u)$ maps
$I_{2,U}(\Qbar)$, where $I_{2,U}:=I_2\cap(U\times B_4)$, continuously
onto $\Hom_{\Qbar}(\Lambda^{(2)}_\ell,\Qbar)$.  Since $N\geq2$,
$I_{2,U}(\Qbar)$ is a nonempty open subset of the irreducible set
$I_2(\Qbar)$, hence irreducible.  Therefore $\Spec\Lambda^{(2)}_\ell$
is irreducible, and Lemma~\ref{geom:components-orbits} shows that
$\Gal(\Kbar/K')$ acts transitively on the set of ordered pairs of exact
two-periodic points lying in distinct cycles.  A fortiori it acts
transitively on the ordered pairs of distinct cycles.

\emph{The field $E$.}
The field $E$ is generated over $K$ by the coordinates $s,p$ of the
$N$ cycles.  The set of cycles is stable under $\Gal(\Kbar/K)$, so every
$K$-embedding of $E$ into $\Kbar$ maps $E$ onto itself; hence $E/K$ is
finite Galois, and the action of $\Gal(\Kbar/K)$ on the cycles factors
through the restriction map onto $G=\Gal(E/K)$, because a cycle is
determined by its coordinates.  An element of $G$ fixing every cycle
fixes all these coordinates and is therefore trivial, so the action of
$G$ is faithful.  The first step gives transitivity for all $n\ge3$ and
the second gives double transitivity for $n\ge7$.
\end{proof}

\begin{Rem}\label{geom:projective-coefficients}
The bound $n\geq7$ in Proposition~\ref{geom:double-transitivity}
comes from prescribing the values and first derivatives at four
points.  The interpolation is performed in the full space
$V_n=\Q[X]_{\leq n}$, that is, on the projective space $\Par$, whereas
$U$ lies in the affine chart $a_n=1$.  This is harmless: $I_{1,U}$ and
$I_{2,U}$ are open subsets of $I_1$ and $I_2$, and only their
irreducibility is used.  For $n=6$ the conclusion on double
transitivity itself fails, as we now show.
\end{Rem}

\subsection{The geometry of six observations}

We first give an exact count of real fixed points on the projective
line, following the idea in \cite[Remark~14(i)]{OkamuraOtobe2022}.
In projective coordinates, a change of variable $M$ replaces the map
$q_h$ by $M q_h M^{-1}$ if the roots of the binary form $H$ are
transformed by $M$.  Indeed, the chain rule applied to
\eqref{geom:homogeneous-map} gives this identity, since for a
representative matrix $A$ and
$J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$
one has $JA^{-t}=(\det A)^{-1}AJ$.

\begin{Lem}\label{lem:real-count}
For $n\ge3$ distinct real observations, all fixed points of $q_h^2$
on $\PP^1(\C)$ are simple.  The only nonreal ones are $\MLE$ and
$\overline{\MLE}$.
\end{Lem}

\begin{proof}
Send one observation to infinity by a real projective transformation.
Let $g$ be the monic polynomial of degree $d=n-1$ with the remaining
transformed observations as roots.  The new map is
$R(t)=t-ng(t)/g'(t)$ by \eqref{geom:homogeneous-map}.
The $d-1$ roots $\xi$ of $g'$ interlace the roots of $g$, so the
residues $-ng(\xi)/g''(\xi)$ are positive.  The polynomial part of
$R$ has slope $-1/d$.  Thus $R$ maps each of its $d$ real intervals
of continuity strictly decreasingly onto $\R$.  Subdivision at the
preimages of the poles gives $d^2$ intervals on each of which $R^2$
increases from $-\infty$ to $+\infty$.  Each of the $d^2-2$ bounded
intervals contains a fixed point.  Together with $\infty$ and the
images of the pair in Lemma~\ref{lem:likelihood-cycle}, these exhaust
the $d^2+1$ projective fixed points counted with multiplicity.
\end{proof}

For six observations send one of them to infinity and translate
the other five to have mean zero, using a real M\"obius transformation
that preserves $\HH$.  Write $g$ for the monic polynomial of the five
finite observations.  Define
\begin{equation}\label{eq:six-poly}
\begin{aligned}
 g(X)&=X^5+aX^3+bX^2+cX+e,\\
 W(Y)&=Y^5+6aY^3-4bY^2+(9a^2-4c)Y-12ab-24e .
\end{aligned}
\end{equation}

\begin{Lem}\label{lem:six-pairs}
The quintic $W$ has five distinct real roots.  The ten unordered
pairs of roots $\{\alpha,\beta\}$ correspond bijectively to the ten
two-cycles of $R(X)=X-6g(X)/g'(X)$.  The cycle is
$\{u+v,u-v\}$, where
\begin{equation}\label{eq:six-pair}
 u=\frac{\alpha+\beta}{2},\qquad
 v^2=3u^2+\frac{3a-\alpha\beta}{2}.
\end{equation}
\end{Lem}

\begin{proof}
The transformed map is $R$ by \eqref{geom:homogeneous-map}, and
$\infty$ is fixed.  By Lemma~\ref{lem:real-count}, its ten cycles
are finite and consist of nine real pairs and one conjugate pair.
Write any one as $\{u+v,u-v\}$ and put $\delta=v^2\ne0$.
Adding and subtracting the identities
$\pm2v g'(u\pm v)=6g(u\pm v)$ gives
\begin{equation}\label{eq:six-elim}
 \delta^2=g'(u),\qquad
 g''(u)\delta=10u\delta^2-6g(u).
\end{equation}
Indeed, the odd part divided by $4v$ is $\delta^2-g'(u)$ and the
even part is $10u\delta^2-g''(u)\delta-6g(u)$.

Set $s=2u$, $r=6u^2+3a-2\delta$.  The remainder on dividing $W(Y)$ by
$Y^2-sY+r$ is
\[
 4\bigl((6u-Y)(g'(u)-\delta^2)
             +10u\delta^2-6g(u)-g''(u)\delta\bigr).
\]
This follows by multiplying the divisor by the quotient
\[
 Y^3+sY^2+(s^2+6a-r)Y+s^3+6as-2rs-4b .
\]
Thus each cycle gives a monic quadratic divisor of $W$ with real
coefficients.  Distinct cycles give distinct divisors, since $s,r$
determine $u,\delta$.  A quintic has at most ten such divisors even
over $\C$, with strict inequality if a root is repeated.  Hence $W$
is squarefree and all its monic quadratic divisors have real
coefficients.  If one root
were nonreal, pairing it with any root other than itself and its
conjugate would give a nonreal coefficient.  This proves the bijection
and \eqref{eq:six-pair}.
\end{proof}

Two disjoint pairs are called \emph{harmonic} if a projective
transformation sending one to $\{0,\infty\}$ sends the other to
$\{t,-t\}$.  For finite pairs with coordinates
\eqref{geom:cycle-coordinates}, applying $X\mapsto(X-z_i)/(X-w_i)$
gives the equivalent symmetric condition
\begin{equation}\label{eq:harmonic}
 2(p_i+p_j)-s_i s_j=0 .
\end{equation}

\begin{Prop}\label{prop:petersen}
For six distinct real observations the graph on the ten two-cycles,
with harmonic pairs as edges, is the Petersen graph.  In the labeling
of Lemma~\ref{lem:six-pairs}, adjacency corresponds to disjointness.
The same holds for the generic polynomial of degree six.  In
particular the action on cycles is not doubly transitive.
\end{Prop}

\begin{proof}
Work in the transformed coordinates of \eqref{eq:six-poly}.
For a pair of roots with sum $s_i$ and product $r_i$ the corresponding
cycle has sum $s_i$ and product $p_i=(r_i-s_i^2-3a)/2$.
The roots of $W$ have sum zero and second elementary symmetric
function $6a$.  For disjoint pairs the fifth root is $-s_i-s_j$, so
\[
 6a=r_i+r_j+s_i s_j-(s_i+s_j)^2.
\]
This is \eqref{eq:harmonic}.  For two pairs sharing a root $\alpha$,
let $\gamma,\epsilon$ be the two unused roots.  Substitution of the
same two symmetric functions gives
\[
 2(p_i+p_j)-s_i s_j=-(\alpha-\gamma)(\alpha-\epsilon)\ne0.
\]
This identifies the graph.  Each vertex has three neighbors among the
other nine vertices.  Taking algebraically independent real observations
realizes the generic case, and \eqref{eq:harmonic} in the original
coordinates is invariant under the Galois group over $K$.
\end{proof}

The automorphism group of this graph is $S_5$.  Indeed its independent
sets of size four are exactly the five stars, each consisting of all
pairs containing a given letter.  A pairwise intersecting family without
a common letter has at most three members.  Each vertex is recovered
as the intersection of two stars, and all permutations of the five
letters act on the graph.

The points $[1:s_i:p_i]$ and their polar lines with respect to the
conic $s^2=4ap$ in coordinates $[a:s:p]$ have the incidences of the
Desargues configuration.  By \eqref{eq:harmonic} each polar line
contains exactly the three neighbors of its vertex.  These are all the
collinear triples, since among any three two-element subsets two
intersect, and these two have a common neighbor whose polar line
they determine.  For a related construction involving binary sextics
see \cite{AvritzerLange2002}.

\subsection{Cycle groups for small sample sizes}

\begin{Prop}\label{prop:small-groups}
For $5\le n\le8$, the Galois groups on cycles over both $K$ and
$L$ are as follows.  The same groups occur over $\Q$ for the sample
$\mathbf b_n=(0,1,\ldots,n-2,n)$.
\[
 \begin{array}{c|rrrr}
 n &5&6&7&8\\ \hline
 N &6&10&15&21\\
 \text{Group}& S_6&S_5&S_{15}&S_{21}
 \end{array}
\]
Here $S_5$ acts on the ten two-element subsets of five letters.
\end{Prop}

\begin{proof}
We give finite-field calculations that only use the point polynomial.
At each prime $\ell$ below, $h=\prod_j(X-b_j)$ has distinct roots,
$\lambda\ne0$ and $\gcd(\Phi,\Phi')=1$ modulo $\ell$.  Form
$f=\Phi/h$ over $\mathbb F_\ell$, with
$P=P_1(X,1)=Xh'-nh$ and $Q=Q_1(X,1)=h'$ as in
\eqref{geom:fixed-point-form}.  The number $a_k$ of unordered cycles
fixed by the $k$th power of Frobenius is given by
\begin{equation}\label{eq:frobcount}
\begin{aligned}
 2a_k={}&\deg\gcd(f,X^{\ell^k}-X)\\
         &+\deg\gcd(f,QX^{\ell^k}-P).
\end{aligned}
\end{equation}
The two terms count points fixed or sent to their partners,
respectively.  Each stable pair contributes twice.  The fixed points
of $q_h$ are exactly the roots of $h$ also in these characteristics,
since $\ell>n$, and $\lambda\ne0$ excludes a cycle through infinity.
To reproduce the table start with $X$ and repeatedly raise to the
$\ell$th power modulo $f$.  We list only the counts needed to recover
the orbit lengths, using $a_k=\sum_{j\mid k}j\,m_j$ for $m_j$ orbits
of length $j$ and $\sum_j j\,m_j=N$.
\[
\begin{array}{ccr|l|l}
 n&\ell&\lambda\bmod\ell&\text{Fixed cycles}&\text{Orbit lengths}\\ \hline
 5&31&19&a_2=a_3=0,\ a_6=6&6\\
  &37&19&a_1=1,\ a_2=3,\ a_3=4&1,2,3\\
  &41&16&a_1=1,\ a_5=6&1,5\\ \hline
 6&11&3 &a_1=0,\ a_5=10&5,5\\
  &19&9 &a_1=a_2=1,\ a_3=4,\ a_6=10&1,3,6\\ \hline
 7&31&1 &a_1=0,\ a_2=2,\ a_{13}=13&2,13\\
  &83&20&a_3=a_5=0,\ a_{15}=15&15\\ \hline
 8&29&13&a_1=0,\ a_2=2,\ a_{19}=19&2,19\\
  &37&13&a_3=a_7=0,\ a_{21}=21&21
\end{array}
\]

We justify the passage from these reductions to the generic group.
The specialized group embeds in the generic group over $L$, with
its action on points and their pairing.  Here is a direct argument.
Let $A=\Q[x_1,\ldots,x_n,1/\eta]$, with $\eta$ evaluated on the
sample coefficients.  Label the roots of $\Psi$ by $\zeta_j$ and let
$\Gamma$ be their Galois group over $L$.  The polynomial
\[
 \prod_{\sigma\in\Gamma}
 \left(V-\sum_{j=1}^{2N}U_j\,\sigma(\zeta_j)\right)
\]
in independent variables $V,U_1,\ldots,U_{2N}$ has coefficients in $A$,
by invariance, integrality and integral closedness.  Extend evaluation
at $\mathbf b_n$ to $A[\zeta_1,\ldots,\zeta_{2N}]$ with values in
$\Qbar$ by lying over.  The specialized roots remain distinct.  Any
automorphism over $\Q$ permutes the specialized linear factors, so
its effect on the identity factor agrees with a member of $\Gamma$.
Comparing coefficients gives the claimed embedding.  The partners
remain paired because $h'$ does not vanish on these roots.  For the
rational sample itself, the same argument over $\mathbb Z_{(\ell)}$
with reduction to $\overline{\mathbb F}_\ell$ realizes Frobenius as
a permutation in the specialized group.  Here $\Psi_{\mathbf b_n}$
is monic over $\mathbb Z_{(\ell)}$ because $\lambda$ is a unit.

For $n=5$ the action is transitive and contains a $5$-cycle, hence
is doubly transitive.  Cubing the element of type $(1,2,3)$ gives
a transposition, and its conjugates give all transpositions.
For $n=6$, Proposition~\ref{prop:petersen} places the action inside
$S_5$.  The two rows give elements of orders five and six.  On five
letters the latter has type $(2,3)$, so its cube is a transposition.
Conjugating this transposition by a $5$-cycle gives the edges of a
connected graph, which generate $S_5$.

For $n=7,8$ the action is transitive and contains an element of type
$(2,N-2)$ with $N-2$ prime.  A nontrivial block system with $b$ blocks
of size $a$ would force the group order to divide $(a!)^b b!$,
impossible since $a,b\le N/2$.  The action is therefore primitive.
The $(N-2)$nd power of the given element is a transposition.
The components of the graph of its conjugates form an invariant
partition, so the graph is connected and these transpositions
generate $S_N$.  In each case the specialized group already attains
the upper bound for the action over $K$, proving all the assertions.
\end{proof}

\section{Permutation groups and base extension}
\label{grp:section}

The passage from the coefficients of a polynomial to its individual roots
enlarges the ground field.  Non-solvability of a Galois group need not survive
an arbitrary enlargement of the ground field.  This section gives a criterion
which will justify that passage in our setting.  The argument uses
double transitivity, rather than a determination of the entire Galois group.

Throughout this section, all permutation groups are finite and act
faithfully.  An action of a group $G$ on a set $\Omega$ is
\emph{transitive} if, for any $\alpha,\beta\in\Omega$, some $g\in G$
satisfies $g\alpha=\beta$.  It is \emph{doubly transitive} if it is transitive
on the ordered pairs of distinct elements of $\Omega$.
A nonempty subset $\Delta\subseteq\Omega$ is a \emph{block} if, for every
$g\in G$, either $g\Delta=\Delta$ or $g\Delta\cap\Delta=\varnothing$.
A transitive action is \emph{primitive} if its only blocks are the
singletons and $\Omega$.  An action is \emph{regular} if it is transitive
and every point stabilizer is trivial.

\begin{Lem}\label{grp:normal-orbits}
Let $G$ act faithfully on a finite set $\Omega$.
\begin{enumerate}
\item Every doubly transitive action is primitive.
\item If the action is primitive, every nontrivial normal subgroup of $G$
      acts transitively on $\Omega$.
\end{enumerate}
\end{Lem}

\begin{proof}
For the first assertion, suppose that a block $\Delta$ contains distinct
points $\alpha$ and $\beta$, and that $\gamma\in\Omega\setminus\Delta$.
Double transitivity supplies an element $g\in G$ such that
$g\alpha=\alpha$ and $g\beta=\gamma$.
Since $\alpha\in g\Delta\cap\Delta$, the block property gives
$g\Delta=\Delta$.  It follows that $\gamma\in\Delta$, a contradiction.

For the second assertion, let $M\triangleleft G$.
For every $g\in G$ and $\alpha\in\Omega$, normality gives
\[
 g(M\alpha)=M(g\alpha).
\]
Consequently, $G$ permutes the $M$-orbits, and each $M$-orbit is a block.
By primitivity, these orbits are either all singletons or consist of the
single set $\Omega$.  In the former case, every element of $M$ fixes every
point of $\Omega$, so faithfulness gives $M=1$.  Thus $M\ne1$ implies
that $M$ is transitive.
\end{proof}

\begin{Lem}\label{grp:solvable-normal}
Let $G$ be a primitive permutation group on a finite set $\Omega$ with
$|\Omega|>1$.  If $G$ has a nontrivial solvable normal subgroup, then
$|\Omega|$ is a prime power.
\end{Lem}

\begin{proof}
Let $M\triangleleft G$ be nontrivial and solvable.
Write $M^{(0)}=M$ and $M^{(j+1)}=[M^{(j)},M^{(j)}]$ for its derived
series.  Since $M$ is solvable, there is a last nontrivial term
$M^{(r)}$.  This subgroup is abelian.  It is characteristic in $M$,
and hence normal in $G$.  Lemma~\ref{grp:normal-orbits} shows that
$M^{(r)}$ is transitive on $\Omega$.

An abelian transitive subgroup of a faithful permutation group is regular.
Indeed, suppose that $a\in M^{(r)}$ fixes $\alpha\in\Omega$.
Every $\beta\in\Omega$ has the form $b\alpha$ for some $b\in M^{(r)}$,
and commutativity gives
\[
 a\beta=ab\alpha=ba\alpha=b\alpha=\beta.
\]
Faithfulness then gives $a=1$.  In particular, $|M^{(r)}|=|\Omega|$.

Choose a prime $p$ dividing $|M^{(r)}|$.  Since $M^{(r)}$ is abelian,
its Sylow $p$-subgroup $P$ is characteristic in $M^{(r)}$, and
therefore normal in $G$.  It is nontrivial, so it too is transitive by
Lemma~\ref{grp:normal-orbits}.  As a subgroup of the regular group
$M^{(r)}$, it acts freely.  Thus
\[
 |P|=|\Omega|=|M^{(r)}|,
\]
and $M^{(r)}=P$ is a $p$-group.  Hence $|\Omega|$ is a power of $p$.
\end{proof}

For the remainder of this section, set
\[
 N_n:=\frac{(n-1)(n-2)}{2}.
\]
The subscript records the dependence on $n$; thus $N_n=N$ in the
notation of Section~\ref{sec:geometry}.

\begin{Lem}\label{grp:not-prime-power}
For every $n\ge5$, the integer $N_n$ is not a prime power.
\end{Lem}

\begin{proof}
If $n=2k+1$, then $k\ge2$ and
\[
 N_n=k(2k-1),\qquad \gcd(k,2k-1)=1.
\]
If $n=2k$, then $k\ge3$ and
\[
 N_n=(k-1)(2k-1),\qquad \gcd(k-1,2k-1)=1.
\]
In each case, the two factors are greater than one and relatively prime.
Their product therefore cannot be a power of one prime.
\end{proof}

\begin{Lem}\label{grp:small-index}
For $n\ge7$, the symmetric group $S_n$ has no subgroup of index $N_n$.
\end{Lem}

\begin{proof}
Suppose that $J\le S_n$.  We examine its natural action on
$\{1,\ldots,n\}$.

First suppose that $J$ is intransitive.  If $J$ fixes a point, then it is
contained in a point stabilizer isomorphic to $S_{n-1}$, so
\[
 [S_n:J]=n[S_{n-1}:J]
\]
after conjugating $J$ if necessary.  In particular, its index is divisible
by $n$.  But
\[
 2N_n=(n-1)(n-2)\equiv2\pmod n,
\]
so $n\nmid N_n$.
If $J$ has no fixed point, one of its orbits has size $k$ with
$2\le k\le n/2$.  The setwise stabilizer of this orbit is isomorphic to
$S_k\times S_{n-k}$.  Consequently,
\[
 [S_n:J]\ge\binom nk\ge\binom n2>N_n.
\]

Next suppose that $J$ is transitive but imprimitive.
There is a partition into $b\ge2$ blocks of a common size $a\ge2$,
where $n=ab$.  The stabilizer of this partition in $S_n$ has order
$(a!)^b b!$.  Therefore
\[
 [S_n:J]\ge P(n,a),
 \qquad
 P(n,a):=\frac{n!}{(a!)^{n/a}(n/a)!}.
\]
The number $P(n,a)$ counts the partitions of an $n$-element set into
unlabelled blocks of size $a$.  Counting first the block containing one
specified point gives
\[
 P(n,a)=\binom{n-1}{a-1}P(n-a,a).
\]
If $a=2$, then $n\ge8$ and
\[
 P(n,2)=(n-1)!!\ge(n-1)(n-3)
       >\frac{(n-1)(n-2)}2=N_n.
\]
If $a=3$, then $n\ge9$, and $n-a\ge6$ can be partitioned into at least
two blocks of size three in more than one way.  Hence
\[
 P(n,3)=\binom{n-1}{2}P(n-3,3)>N_n.
\]
Finally, if $a\ge4$, then $a\le n/2$ and $n\ge8$, so monotonicity of
binomial coefficients up to their midpoint gives
\[
 P(n,a)\ge\binom{n-1}{a-1}
          \ge\binom{n-1}{3}
          >\binom{n-1}{2}=N_n.
\]

It remains to consider the case where $J$ is primitive.
If $A_n\subseteq J$, its index is one or two, and is not $N_n$.
Otherwise, Bochert's theorem \cite{Bochert1889} gives
\[
 [S_n:J]\ge\left\lfloor\frac{n+1}{2}\right\rfloor!;
\]
see \cite[Section~3]{Praeger1983} and \cite[Section~3.3]{DixonMortimer1996}.
This bound is strictly greater than $N_n$ for all $n\ge7$.
For completeness, at $n=7$ and $n=8$ the comparisons are respectively
$24>15$ and $24>21$.
Increasing $n$ by two multiplies the factorial by
$\lfloor(n+3)/2\rfloor\ge5$, whereas
\[
 \frac{N_{n+2}}{N_n}
 =\frac{n(n+1)}{(n-1)(n-2)}<2
 \qquad(n\ge7).
\]
Induction separately over odd and even $n$ proves the claimed inequality.
All cases therefore exclude $[S_n:J]=N_n$.
\end{proof}

\begin{Rem}\label{grp:small-index-threshold}
The restriction $n\ge7$ in Lemma~\ref{grp:small-index} is relevant.
For $n=6$, the stabilizer in $S_6$ of a partition into two three-element
blocks has index $10=N_6$.  Thus the small-index argument does not
subsume the separate treatment of the smallest sample sizes.
The lemma is also specific to $S_n$ rather than $A_n$: for $n=7$, the
alternating group $A_7$ does have a subgroup of index $15=N_7$, namely a
copy of $\mathrm{PSL}(2,7)$, and it even acts doubly transitively on
$15$ points.
\end{Rem}

We also recall why the only quotient groups of $S_n$, for $n\ge5$, are
$1$, $C_2$, and $S_n$.  Here $C_2$ denotes the cyclic group of order two.
By simplicity of $A_n$, a normal subgroup $M\triangleleft S_n$ has
$M\cap A_n=1$ or $A_n$.
In the latter case, $M=A_n$ or $S_n$.
In the former case, $[M,A_n]\subseteq M\cap A_n=1$, so $M$
centralizes $A_n$.
The centralizer of $A_n$ in $S_n$ is trivial.  Indeed, an element of that
centralizer commutes with every three-cycle and consequently preserves
its three-element support.  If it sent $i$ to $j\ne i$, a three-element
set containing $i$ but not $j$ would contradict that preservation.
Thus $M=1$, establishing the assertion about quotients.

\begin{Prop}\label{grp:descent}
Let $n\ge7$, let $K$ be a field, and let $E/K$ and $L/K$ be finite
Galois extensions in a common algebraic closure.
Suppose that
\begin{enumerate}
\item $\Gal(L/K)$ is isomorphic to $S_n$;
\item $G:=\Gal(E/K)$ has a faithful doubly transitive action on a set
      $\Omega$ of cardinality $N_n$.
\end{enumerate}
Then, through restriction to $E$, the group $\Gal(EL/L)$ acts
faithfully and transitively on $\Omega$ and is non-solvable.
\end{Prop}

\begin{proof}
Put $F=E\cap L$.  The usual restriction isomorphism for a compositum is
\[
 \Gal(EL/L)\cong\Gal(E/F)=:H.
\]
To justify the restriction isomorphism, its image in $\Gal(E/K)$
has fixed field $E\cap L$: an element of $E$ fixed by all
$L$-automorphisms of $EL$ belongs to $L$, since $EL/L$ is Galois.
The Galois correspondence therefore identifies this image with
$\Gal(E/F)$.  The extension $F/K$ is normal because every
$K$-embedding preserves both $E$ and $L$, and hence their intersection.
In particular, $H\triangleleft G$.
The action of $G$ is primitive by Lemma~\ref{grp:normal-orbits}.
If $H$ were nontrivial and solvable,
Lemma~\ref{grp:solvable-normal} would imply that $N_n$ is a prime power,
contrary to Lemma~\ref{grp:not-prime-power}.

It remains to exclude $H=1$.
This equality would give $E=F\subseteq L$.  Since $E/K$ is Galois,
restriction would then make $G$ a quotient of
$\Gal(L/K)\cong S_n$.
The preceding description of the quotients of $S_n$ leaves only
$1$, $C_2$, or $S_n$ as possibilities.
A transitive group on $N_n\ge15$ points has order at least $N_n$,
so the first two possibilities are excluded.  Therefore $G\cong S_n$.
For any $\omega\in\Omega$, the orbit--stabilizer formula would give
\[
 [G:G_\omega]=|\Omega|=N_n,
\]
contradicting Lemma~\ref{grp:small-index}.
Hence $H\ne1$, and the earlier argument shows that $H$ is not solvable.
Finally, since $H$ is a nontrivial normal subgroup of the primitive group
$G$, Lemma~\ref{grp:normal-orbits} gives its transitivity on $\Omega$.
\end{proof}

\begin{Rem}\label{grp:what-descends}
In the application, $K$ is the field generated by the coefficients of
the general sample polynomial, $L$ is the field obtained by adjoining its
individual roots, and $\Omega$ is the set of unordered two-cycles.
Proposition~\ref{grp:descent} proves transitivity and non-solvability
over this enlarged sample field.  It does not identify the group with
the full symmetric group on $\Omega$.
Nor does it, by itself, prove irreducibility over $L$ of the polynomial
$\Psi$ of Lemma~\ref{geom:good-open}, whose roots are the individual
points in these cycles.  That latter action has
$2N_n$ points, whereas the action considered here has $N_n$ unordered
pairs.  The argument below will use a separating coordinate for the
unordered pairs, which is exactly what the proposition controls.
\end{Rem}

\section{A resolvent over the sample field}
\label{sec:resolvent}

Throughout this section and the next, $n\ge5$.
We return to the fields $K\subset L$ in \eqref{eq:generic-fields}.
Recall from Section~\ref{sec:geometry} that $K$ is the fraction field
of $\OO(U)$, where $U$ is the open set of Lemma~\ref{geom:good-open}.
Let
\[
 \Omega=\{\gamma_1,\ldots,\gamma_N\},\qquad
 \gamma_i=\{z_i,w_i\},
\]
be the set of exact two-cycles of the generic map, and put
\[
 s_i=z_i+w_i,\qquad p_i=z_iw_i,
 \qquad E=K(s_i,p_i:1\le i\le N).
\]
The letters $z_i,w_i$ only label the points in a cycle; the coordinates
$s_i,p_i$ do not depend on that labeling.

\begin{Prop}\label{prop:sample-group}
The extension $EL/L$ is finite Galois.  Its Galois group acts faithfully
and transitively on $\Omega$, and is non-solvable.
\end{Prop}

\begin{proof}
For $n=5,6$ this is Proposition~\ref{prop:small-groups}.
Suppose $n\ge7$.  By Lemma~\ref{lem:generic-Sn}, $\Gal(L/K)=S_n$.
By Proposition~\ref{geom:double-transitivity}, $E/K$ is finite Galois
with a faithful doubly transitive action on $\Omega$.
Its cardinality is $N=(n-1)(n-2)/2$.  Proposition~\ref{grp:descent}
therefore applies.  Faithfulness over $L$ follows either by restriction
to $E$ or because $EL$ is generated over $L$ by all the cycle coordinates.
\end{proof}

To pass from a pair of coordinates to a single polynomial, we use a
separating linear combination.  This avoids assuming, without proof,
that the sums $s_i$ alone distinguish the cycles.

\begin{Lem}\label{lem:separating-coordinate}
There is a rational number $c$ such that the elements
\begin{equation}\label{eq:cycle-resolvent-roots}
 r_i=s_i+cp_i\qquad(1\le i\le N)
\end{equation}
are pairwise distinct.  For any such $c$, the polynomial
\begin{equation}\label{eq:cycle-resolvent}
 B_n(Y)=\prod_{i=1}^N(Y-r_i)
\end{equation}
belongs to $K[Y]$, and its splitting field over $K$ is exactly $E$.
Its splitting field over $L$ is exactly $EL$.
\end{Lem}

\begin{proof}
For $i\ne j$, the pairs $(s_i,p_i)$ and $(s_j,p_j)$ are different,
because they determine different quadratic polynomials
$X^2-s_iX+p_i$ and $X^2-s_jX+p_j$.
If $p_i=p_j$, then $s_i\ne s_j$, and $s_i+cp_i=s_j+cp_j$ is
impossible.  If $p_i\ne p_j$, that equality excludes at most the one
value
\[
 c=-\frac{s_i-s_j}{p_i-p_j}.
\]
This value lies in $E$ and need not belong to $\Q$.  Since there are
only finitely many pairs $i,j$, only finitely many rational numbers are
excluded.  Choose any other $c\in\Q$.

The group $G=\Gal(E/K)$ permutes the $r_i$ in the same way as the
cycles.  Hence it fixes all coefficients of \eqref{eq:cycle-resolvent},
which therefore belong to $K$.
Let $E'=K(r_1,\ldots,r_N)\subseteq E$.  An element of
$\Gal(E/E')$ fixes every $r_i$.  Because the $r_i$ are distinct, it
fixes every cycle, and hence all $s_i,p_i$.  Thus this subgroup is
trivial, and the Galois correspondence gives $E'=E$.
The assertion over $L$ follows by taking composita with $L$.
\end{proof}

\begin{Thm}\label{thm:generic-resolvent}
For each $n\ge5$, there is a $c\in\Q$ for which $B_n$ in
\eqref{eq:cycle-resolvent}, viewed as a polynomial over
$L=\Q(x_1,\ldots,x_n)$, is irreducible of degree $N$ and has a
non-solvable Galois group.  Both conclusions remain true over
$\C(x_1,\ldots,x_n)$.
\end{Thm}

\begin{proof}
Choose $c$ by Lemma~\ref{lem:separating-coordinate}.  That lemma
identifies the splitting field over $L$ with $EL$.
By Proposition~\ref{prop:sample-group}, its Galois group is
non-solvable and acts transitively on the cycles, and thus on the
distinct roots $r_i$.  A separable polynomial is irreducible precisely
when its Galois group is transitive on its roots.  To recall why, the
orbit of a root consists of its conjugates over the ground field;
the product over that orbit is its minimal polynomial.  A single orbit
therefore means that the minimal polynomial has all $N$ roots of $B_n$.

For the assertion over $\C$, put $K_{\C}=\C(a_0,\ldots,a_{n-1})$ and
$L_{\C}=\C(x_1,\ldots,x_n)$.  The incidence arguments in
Proposition~\ref{geom:double-transitivity} work over $\C$ in place of
$\Qbar$.  Hence the cycle group over $K_{\C}$ is transitive, and doubly
transitive for $n\ge7$.  Since $\Gal(L_{\C}/K_{\C})=S_n$ by the same
symmetric-function argument, Proposition~\ref{grp:descent} applies
for $n\ge7$.

For $n=5,6$ put $m=6,5$, respectively.  The cycle group over $K_{\C}$
is normal in the group $S_m$ over $K$ of
Proposition~\ref{prop:small-groups}.  Indeed, choose a transcendence
basis $\mathcal T$ of $\C/\Q$.  Adjoining $\mathcal T$ to $K$ does
not change the finite Galois group, and $K_{\C}/K(\mathcal T)$ is
normal and algebraic.  The intersection of the splitting field over
$K(\mathcal T)$ with $K_{\C}$ is therefore normal over $K(\mathcal T)$.
By transitivity the group over $K_{\C}$ is nontrivial, so it
contains $A_m$.  Passing from $K_{\C}$ to $L_{\C}$ again gives a normal
subgroup, with quotient also a quotient of $S_n$ by the intersection
argument of Proposition~\ref{grp:descent}.  Neither $S_m$ nor $A_m$
is a quotient of $S_n$ for these two pairs $(n,m)$.  The subgroup
therefore still contains $A_m$.  This is transitive in the natural
action on six letters and, for $m=5$, on the ten two-element
subsets of five letters.  It is non-solvable in both cases.
\end{proof}

In particular, no point $z$ in a generic two-cycle is expressible by
radicals over $\C(x_1,\ldots,x_n)$.  Otherwise the same would hold for
$z+q_h(z)+czq_h(z)$, a root of $B_n$.  The proof of
Lemma~\ref{lem:radical-normal-closure} works over any field of
characteristic zero.  This gives the obstruction for the algebraic
branch defining the MLE even when complex constants are allowed.

\section{Specialization and the main theorem}
\label{sec:specialization}

The generic statement in Theorem~\ref{thm:generic-resolvent} is not yet
the pointwise statement required by Theorem~\ref{thm:main}.
In particular, merely keeping a polynomial irreducible under
specialization would not suffice: its Galois group could become
solvable.  We use the form of Hilbert's irreducibility theorem that
preserves the full arithmetic Galois group.

\begin{Thm}[Hilbert specialization, {\cite[Proposition~3.3.5 and Theorem~3.4.1]{Serre2008}}]\label{thm:hilbert}
Let $\mathbf t=(t_1,\ldots,t_m)$ be algebraically independent over
$\Q$, and let
$f(\mathbf t,Y)\in\Q(\mathbf t)[Y]$ be a monic irreducible polynomial.
Let $\Gamma$ be its Galois group, with its permutation action on the
roots.  In every nonempty Zariski open subset of $\Aff^m_\Q$, there
are rational points $\mathbf b$ such that the coefficients are defined,
$f(\mathbf b,Y)$ has the same degree, is separable and irreducible, and
has Galois group $\Gamma$ with the same permutation action.
\end{Thm}

\begin{proof}
By \cite[Proposition~3.3.5]{Serre2008}, the specializations that fail
these conclusions lie in a thin subset of $\Aff^m(\Q)$.
Here a thin set is a subset of a finite union of sets of two kinds:
rational points in a proper closed subvariety, and images of rational
points under dominant generically finite maps of degree at least two
from irreducible varieties of dimension $m$.
Hilbert's irreducibility theorem for number fields,
\cite[Theorem~3.4.1]{Serre2008}, says that $\Aff^m(\Q)$ is not thin.
Adding the complement of a prescribed nonempty open subset to the
exceptional set still gives a thin set, so a desired rational point
exists.  The same argument for every smaller nonempty open subset
gives Zariski density.  The cited proposition concerns the arithmetic
Galois group of $f$ over $\Q(\mathbf t)$ and does not require the
splitting field of $f$ to be regular over $\Q$.  For the general theory
of Hilbertian fields and of Galois groups under specialization, see
also \cite[Chapters~12 and~13]{FriedJarden2008}.
\end{proof}

The next lemma makes precise the sense in which the cycle resolvent
$B_n$ specializes to the cycle resolvent of a particular polynomial.
It uses only resultants.

\begin{Lem}\label{lem:resolvent-regular}
Let $U$, $\eta$ and $\Psi$ be as in Lemma~\ref{geom:good-open}, let
$c\in\Q$ be as in Lemma~\ref{lem:separating-coordinate}, and let $B_n$
be the polynomial \eqref{eq:cycle-resolvent}.  Then $B_n\in\OO(U)[Y]$,
the discriminant of $B_n$ is a nonzero element of $\OO(U)$, and for
every $[h]\in U(\Qbar)$,
\begin{equation}\label{eq:specialized-product}
 B_{n,h}(Y)
 =\prod_{\{z,w\}\in\cycles(h)}
       (Y-z-w-czw),
\end{equation}
where $B_{n,h}$ is the polynomial obtained by evaluating the coefficients
of $B_n$ at $[h]$, and $\cycles(h)$ is the set of exact two-cycles of
$q_h$.
\end{Lem}

\begin{proof}
Write $h=X^n+a_{n-1}X^{n-1}+\cdots+a_0\in\OO(U)[X]$ and put
\[
 \chi(X):=Xh'(X)+(1+cX)\bigl(Xh'(X)-nh(X)\bigr)\in\OO(U)[X].
\]
Let $k\supseteq\Q$ be an algebraically closed field and $[h]\in U(k)$.
For every exact two-periodic point $\zeta$ of $q_h$,
Lemma~\ref{geom:good-open} gives $h'(\zeta)\ne0$, and
\begin{equation}\label{eq:resolvent-coordinate-function}
 \frac{\chi_h(\zeta)}{h'(\zeta)}
 =\zeta+q_h(\zeta)+c\,\zeta q_h(\zeta)=:\varrho(\zeta).
\end{equation}
The value $\varrho(\zeta)$ depends only on the cycle
$\{\zeta,q_h(\zeta)\}$, and $\varrho(z_i)=\varrho(w_i)=r_i$ for the
cycles of the generic map.

We use the following property of resultants.  Let $\mathcal B$ be an
integral domain, let $f\in\mathcal B[X]$ be monic of degree $m$, and let
$g\in\mathcal B[X]$ have degree at most $m'$.  The resultant
$\Res_X(f,g)$, formed with the formal degrees $m$ and $m'$, is a
polynomial with integer coefficients in the coefficients of $f$ and $g$,
and
\begin{equation}\label{eq:resultant-product}
 \Res_X(f,g)=\prod_{j=1}^{m}g(\alpha_j),
\end{equation}
where $\alpha_1,\ldots,\alpha_m$ are the roots of $f$ in an algebraic
closure of the fraction field of $\mathcal B$.  Being polynomial in the
coefficients, the resultant is compatible with every ring homomorphism
$\mathcal B\to\mathcal B'$ to another integral domain, provided the
formal degrees are kept.

Apply this with $\mathcal B=\OO(U)[Y]$, $f=\Psi$, $m=2N$, and with
$g=Yh'(X)-\chi(X)$ and $g=h'(X)$, both of degree at most $n$ in $X$;
take $m'=n$.  Let $\zeta_1,\ldots,\zeta_{2N}$ be the roots of $\Psi$ in
an algebraic closure of $K$.  By \eqref{eq:resultant-product} and
\eqref{eq:resolvent-coordinate-function},
\begin{equation}\label{eq:resultant-identity}
 \Res_X(\Psi,Yh'-\chi)
 =\prod_{j=1}^{2N}h'(\zeta_j)\bigl(Y-\varrho(\zeta_j)\bigr)
 =\Res_X(\Psi,h')\,B_n(Y)^2
\end{equation}
in $\OO(U)[Y]$, where the last equality uses that each cycle
$\{z_i,w_i\}$ contributes the two factors
$(Y-r_i)$.  Evaluating at a point $[h]\in U(\Qbar)$ and using
\eqref{eq:resultant-product} for $\Psi_h$, whose roots are the exact
two-periodic points of $q_h$, we see that
$\Res_X(\Psi,h')\in\OO(U)$ does not vanish at any point of $U(\Qbar)$,
because $h'$ does not vanish at the two-periodic points.  Hence
$\Res_X(\Psi,h')$ is a unit of $\OO(U)$, and $B_n^2\in\OO(U)[Y]$.
The roots $r_i$ of $B_n$ are roots of the monic polynomial
$B_n^2\in\OO(U)[Y]$ and are therefore integral over $\OO(U)$.  The
coefficients of $B_n$ are symmetric polynomials in the $r_i$, so they
are integral over $\OO(U)$, and they lie in $K$ by
Lemma~\ref{lem:separating-coordinate}.  Since $\OO(U)$ is integrally
closed in $K$, we obtain $B_n\in\OO(U)[Y]$.  The discriminant of $B_n$
lies in $\OO(U)$ and is nonzero because the $r_i$ are distinct.

Now let $[h]\in U(\Qbar)$.  Evaluating \eqref{eq:resultant-identity} at
$[h]$ and using \eqref{eq:resultant-product} for $\Psi_h$ and
\eqref{eq:resolvent-coordinate-function} for the two-periodic points of
$q_h$, we obtain
\[
 \Res_X(\Psi_h,h')\prod_{\{z,w\}\in\cycles(h)}(Y-z-w-czw)^2
 =\Res_X(\Psi_h,h')\,B_{n,h}(Y)^2
\]
in $\Qbar[Y]$, with $\Res_X(\Psi_h,h')\ne0$.  Both $B_{n,h}$ and the
product in \eqref{eq:specialized-product} are monic of degree $N$, and
two monic polynomials $f_1,f_2$ with $f_1^2=f_2^2$ are equal, because
$(f_1-f_2)(f_1+f_2)=0$ and $f_1+f_2\ne0$.  This proves
\eqref{eq:specialized-product}.
\end{proof}

We spell out the open conditions used in this application.  Let $U$ be
the open subset from Lemma~\ref{geom:good-open}.  The elementary
symmetric map
\[
 \rho\colon\Aff^n_\Q\longrightarrow\{a_n=1\}\simeq\Aff^n_\Q,
 \qquad
 (x_1,\ldots,x_n)\longmapsto(a_0,\ldots,a_{n-1}),
\]
where $\prod_{j=1}^n(X-x_j)=X^n+a_{n-1}X^{n-1}+\cdots+a_0$,
is dominant: over an algebraic closure every monic polynomial splits.
Thus $\rho^{-1}(U)$ is a nonempty open subset of $\Aff^n_\Q$.
The coefficients of $B_n$ are elements of $\OO(U)\subset K\subset L$,
that is, rational functions of $x_1,\ldots,x_n$ whose denominators are
powers of $\eta(a_0,\ldots,a_{n-1})$; they are defined at every point of
$\rho^{-1}(U)$.  Let $W\subseteq\rho^{-1}(U)$ be the nonempty open subset
on which the discriminant of $B_n$ does not vanish.  The sample
coordinates are distinct on $W$, because $U$ already requires
squarefreeness of $h$.  For $\mathbf b=(b_1,\ldots,b_n)\in W(\Q)$, put
$h_{\mathbf b}:=\prod_{j=1}^n(X-b_j)$, so that
$\rho(\mathbf b)=[h_{\mathbf b}]\in U(\Q)$.  The specialization of
$B_n\in L[Y]$ at $\mathbf x=\mathbf b$ is the polynomial
$B_{n,h_{\mathbf b}}$ of Lemma~\ref{lem:resolvent-regular}, and by
\eqref{eq:specialized-product},
\begin{equation}\label{eq:specialized-sample-product}
 B_{n,\mathbf b}(Y):=B_{n,h_{\mathbf b}}(Y)
 =\prod_{\{z,w\}\in\cycles(h_{\mathbf b})}
       (Y-z-w-czw);
\end{equation}
its roots are distinct because $\mathbf b\in W$.

\begin{Prop}\label{prop:rational-obstruction}
For every $n\ge5$, there is a Zariski dense set of rational tuples
$\mathbf b=(b_1,\ldots,b_n)$ with distinct coordinates for which the
joint Cauchy estimate $\MLE(\mathbf b)$ is not expressible by radicals
over $\Q$.
\end{Prop}

\begin{proof}
Apply Theorem~\ref{thm:hilbert} to the polynomial in
Theorem~\ref{thm:generic-resolvent}, with the parameters equal to the
sample variables $x_1,\ldots,x_n$ and with the open subset $W$ just
constructed.  It gives a Zariski dense set of rational tuples
$\mathbf b\in W$ for which $B_{n,\mathbf b}$ is irreducible and
has the same non-solvable Galois group.

Every $b_j$ is real, and the $b_j$ are distinct.  The MLE therefore
exists in $\HH$.  By Lemma~\ref{lem:likelihood-cycle},
$\{\MLE,\overline{\MLE}\}$ is one of the cycles appearing in
\eqref{eq:specialized-sample-product}.  Hence
\begin{equation}\label{eq:mle-resolvent-coordinate}
 r_*=\MLE+q_{h_{\mathbf b}}(\MLE)
            +c\MLE q_{h_{\mathbf b}}(\MLE)
     =2\widehat\mu+c(\widehat\mu^2+\widehat\sigma^2)
\end{equation}
is a root of $B_{n,\mathbf b}$.
The coefficients of $q_{h_{\mathbf b}}$ are rational, and its denominator
does not vanish at $\MLE$ because all zeros of $h'_{\mathbf b}$ are
real.  Thus
\begin{equation}\label{eq:field-containment-r}
 r_*\in\Q(\MLE).
\end{equation}

If $\MLE$ were expressible by radicals, the same radical tower would
contain $r_*$.  This contradicts
Lemma~\ref{lem:radical-normal-closure}, since $B_{n,\mathbf b}$ is
irreducible and has a non-solvable Galois group.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:rational-obstruction} gives the density assertion
for every $n\ge5$.  Sort any one of the resulting samples.  The
likelihood and its unique maximizer are invariant under permutations,
so the sorted sample gives the required point of $D_n\cap\Q^n$.
\end{proof}

\section{Reductions to a sextic and a quintic}\label{sec:sextic}

\subsection{The sextic and root selection for five observations}

For $n=5$ the likelihood polynomial $R_5$ of
\cite[Section~4, p.~2583]{OkamuraOtobe2022} has degree at most twelve.
Since \eqref{eq:N-intro} gives $N=6$, it is natural to seek a sextic
whose roots label the unordered two-cycles.  After a change of
coordinates, their midpoints serve this purpose except in a symmetric
case.  The sign of a single coefficient determines which of the two
middle roots gives the estimate.

Let $x_1<\cdots<x_5$ and fix $\tau>0$.  Put
\begin{equation}\label{eq:five-map}
 c_5=\frac14\sum_{j=2}^5\frac{1}{x_j-x_1},\qquad
 T(z)=\tau\left(c_5-\frac{1}{z-x_1}\right).
\end{equation}
This real M\"obius transformation preserves $\HH$, sends $x_1$ to
$\infty$ and centers the remaining four observations.  Thus
\begin{equation}\label{eq:five-quartic}
 g(t)=\prod_{j=2}^5(t-T(x_j))=t^4+pt^2+qt+r,\qquad
 p=-\frac12\sum_{j=2}^5T(x_j)^2<0.
\end{equation}
One may take $\tau=1$ or choose it to clear denominators for a
rational sample.

\begin{Thm}\label{thm:five-sextic}
Write $T(\MLE)=m+iv$, where $v>0$.
If $q\ne0$, the sextic
\begin{equation}\label{eq:five-sextic}
\begin{aligned}
 F_5(t)={}&64t^6+160pt^4+64qt^3\\
        &+(84p^2-80r)t^2+96pqt+27q^2
\end{aligned}
\end{equation}
has six distinct real roots $m_1<\cdots<m_6$, and
\begin{equation}\label{eq:five-choice}
 m=\begin{cases}
 m_4 & \text{if } q>0,\\
 m_3 & \text{if } q<0,
 \end{cases}
 \qquad
 v=\sqrt{-\frac{3g'(m)}{4m}}.
\end{equation}
More precisely, if $a<b<e$ are the zeros of $g'$, then $m$ is the
unique root of $F_5$ in $(b,e)$ for $q>0$ and in $(a,b)$ for $q<0$.
If $q=0$, then
\[
 m=0,\qquad v^2=\frac{\sqrt{p^2+60r}-p}{6}.
\]
In both cases the joint estimate is
\begin{equation}\label{eq:five-recover}
 \MLE=x_1+\frac{\tau}{\tau c_5-m-iv}.
\end{equation}
\end{Thm}

\begin{proof}
We first describe the effect of \eqref{eq:five-map} on the rational
map $q_h$ of \eqref{eq:q-intro}.  Since $g(T(z))$ is a nonzero
constant times $h(z)/(z-x_1)^5$, logarithmic differentiation gives
\[
 \frac{g'(T(z))}{g(T(z))}
 =\frac{(z-x_1)^2}{\tau}
    \left(\frac{h'(z)}{h(z)}-\frac{5}{z-x_1}\right)
 =\frac{5}{T(z)-T(q_h(z))}.
\]
Consequently
\begin{equation}\label{eq:five-conjugate}
 \mathcal{R}(t):=(T\circ q_h\circ T^{-1})(t)=t-5\frac{g(t)}{g'(t)}.
\end{equation}
In particular $\{m+iv,m-iv\}$ is an exact two-cycle of $\mathcal{R}$ by
Lemma~\ref{lem:likelihood-cycle}.  The factor $5$ in
\eqref{eq:five-conjugate} accounts for all five observations, including
the one sent to infinity.

\smallskip
\noindent\emph{The six midpoints.}
By Lemma~\ref{lem:real-count}, the six cycles comprise five real
pairs and the conjugate pair.  All are finite in the transformed
coordinates because $\infty$ is now a fixed point of $\mathcal{R}$.
In particular every midpoint is real.

\smallskip
\noindent\emph{Elimination.}
Write any of these cycles as $\{u+d,u-d\}$, where $d\ne0$, and set
$\delta=d^2$.  The two equations
\[
 2dg'(u+d)=5g(u+d),\qquad -2dg'(u-d)=5g(u-d)
\]
give, by addition and subtraction,
\begin{equation}\label{eq:five-pair}
 3\delta^2-\tfrac12 g''(u)\delta-5g(u)=0,\qquad 4u\delta=3g'(u).
\end{equation}
For $q\ne0$ the second equation excludes $u=0$ and determines $\delta$
from $u$.  Thus the six midpoints are distinct, since $u$ and $\delta$
determine the unordered pair.  Eliminating $\delta$ gives
\[
 27g'(u)^2-6ug''(u)g'(u)-80u^2g(u)=F_5(u)=0.
\]
This proves the assertion about the roots of $F_5$.  Precisely one root
satisfies $3g'(u)/(4u)<0$, namely $m$, for which $\delta=-v^2$.

\smallskip
\noindent\emph{Ordering the roots.}
Write $a<b<e$ for the zeros of $g'$.  The roots of $g$ are real
and distinct, so $g(a),g(e)<0<g(b)$.
Suppose $q>0$.  Since $g'(0)=q$ and $a+b+e=0$, we have $a<0<b<e$.
At a zero $\xi$ of $g'$ we have $F_5(\xi)=-80\xi^2g(\xi)$, whence
\[
 F_5(0)>0,\qquad F_5(b)<0,\qquad F_5(e)>0.
\]
There is a root in $(b,e)$, where $g'(t)/t<0$, so it is the only
root in that interval and equals $m$.  On $(0,b)$ we have $g'>0$ and $g''<0$.
Both $V(t)=g'(t)/t$ and $-g''(t)$ are positive and strictly decreasing
there.  Hence
\[
 F_5(t)/t^2=27V(t)^2-6g''(t)V(t)-80g(t)
\]
is strictly decreasing, so exactly one root lies in $(0,b)$.
Descartes' rule of signs applied to $F_5(t)$ and $F_5(-t)$ gives at most
four positive and at most two negative roots, respectively, regardless
of the sign of $84p^2-80r$.  Since all six roots are real and nonzero,
$m$ is the second positive root and therefore $m_4$.
Replacing $g(t)$ by $g(-t)$ replaces $F_5(t)$ by $F_5(-t)$ and reverses
the order of the midpoints.  This gives $m=m_3\in(a,b)$ for $q<0$.

Finally, if $q=0$, then $g$ is even and $\mathcal{R}$ is odd.  Negation preserves
the unique nonreal cycle, so $m=0$.  The roots of $g$ occur in opposite
pairs and $r>0$.  Substituting $u=0$ and $\delta=-v^2$ in
\eqref{eq:five-pair} gives $3v^4+pv^2-5r=0$, with the stated positive
solution for $v^2$.  Inverting $T$ gives \eqref{eq:five-recover}.
\end{proof}

\begin{Exa}\label{exa:five-galois}
Take $(x_1,\ldots,x_5)=(0,4,7,14,28)$ and $\tau=56$.
Then $T(z)=7-56/z$, so the four finite observations become
$-7,-1,3,5$.  We obtain
\[
\begin{aligned}
 g(t)&=t^4-42t^2+64t+105,\\
 f(t):=F_5(t)/64&=t^6-105t^4+64t^3+2184t^2-4032t+1728.
\end{aligned}
\]
Here $q>0$, so $m=m_4\simeq1.277957$ and
$\MLE\simeq6.013899+4.763332i$.

In fact $\Gal(f/\Q)=S_6$.  The following table gives the degrees of
the irreducible factors of the squarefree reductions of $f$.  For
verification the middle column records
$\deg\gcd(f,t^{\ell^k}-t)$ over $\mathbb F_\ell$ for $1\le k\le6$.
\[
\begin{array}{c|c|c}
 \ell & \text{GCD degrees} & \text{Factor degrees}\\ \hline
 37 & 1,1,1,1,6,1 & 1,5\\
 41 & 4,6,4,6,4,6 & 1,1,1,1,2\\
 43 & 0,0,0,0,0,6 & 6
\end{array}
\]
Irreducibility modulo $43$ gives transitivity.  By Dedekind's
theorem, the factorizations modulo $37$ and $41$ give a $5$-cycle
and a transposition, respectively.  The $5$-cycle makes the stabilizer of its fixed
letter transitive on the other five letters.  Double transitivity
now gives every transposition by conjugation.

By \eqref{eq:five-conjugate},
$2m=T(\MLE)+\mathcal{R}(T(\MLE))$, so $m\in\Q(\MLE)$.
Since $v^2\in\Q(m)$ and $iv\notin\R$, we have
\[
 \Q(\MLE)=\Q(m,iv),\qquad [\Q(\MLE):\Q]=2\cdot6=12.
\]
Lemma~\ref{lem:radical-normal-closure} applied to $m$ gives a direct
proof of non-expressibility by radicals for this sample.
\end{Exa}

\begin{Rem}\label{rem:five-modular}
The reduction also permits the use of special functions.
For $q\ne0$ the smooth projective model of $y^2=F_5(t)$ has genus two.
By Gu\`ardia \cite[Theorem~9.1]{Guardia2002}, its six finite branch
points can be recovered from a period matrix of the curve and the
gradients of the Riemann theta
function at the six odd half-periods.  Ordering the resulting values
and applying \eqref{eq:five-choice} selects the estimate.
For the reduction of the general sextic to inversion on the level-three
Hilbert modular surface for $\Q(\sqrt5)$, see
\cite[Proposition~4.14(3)]{FarbKisinWolfson2023} and
\cite[Section~5]{Raman2026}.  These constructions involve operations
beyond the radical extensions of Definition~\ref{def:radicals}.
\end{Rem}

\subsection{The quintic and root selection for six observations}

The reduction of Lemma~\ref{lem:six-pairs} has a uniform selection
rule.  For $x_1<\cdots<x_6$ and any $\tau>0$ put
\[
 c_6=\frac15\sum_{j=2}^6\frac1{x_j-x_1},\qquad
 T(z)=\tau\left(c_6-\frac1{z-x_1}\right).
\]
Use $g(X)=\prod_{j=2}^6(X-T(x_j))$ and form $W$ by
\eqref{eq:six-poly}.  The transformation preserves $\HH$.

\begin{Thm}\label{thm:six-quintic}
Let $y_1<\cdots<y_5$ be the roots of $W$.  Put
\[
 m=\frac{y_2+y_4}{2},\qquad
 \delta=3m^2+\frac{3a-y_2y_4}{2}.
\]
Then $\delta<0$ and the joint estimate is
\begin{equation}\label{eq:six-recover}
 \MLE=x_1+\frac{\tau}{\tau c_6-m-i\sqrt{-\delta}}.
\end{equation}
For rational $\tau>0$ and generic observations the Galois group
of $W$ over the sample field $L$ is $S_5$.
\end{Thm}

\begin{proof}
Consider all ordered real tuples $b_1<\cdots<b_5$ of sum zero
as the five finite observations, with one more at infinity.  Each arises
by the displayed transformation, since one may take $x_1=0$,
$\tau=1$ and $x_{j+1}=1/(c_6-b_j)$ for any $c_6>b_5$.
This parameter set is convex.  By Lemma~\ref{lem:six-pairs} the
ordered roots of $W$ are continuous throughout it.  For each $i<j$
the value of $v^2$ in \eqref{eq:six-pair} for $\{y_i,y_j\}$ is
continuous and never zero, so its sign is constant.  Exactly one
pair has negative sign, by Lemma~\ref{lem:real-count}.
For $(-2,-1,0,1,2)$,
\[
 g(X)=X^5-5X^3+4X,\qquad W(Y)=Y(Y^2-11)(Y^2-19).
\]
The pair $\{-\sqrt{11},\sqrt{11}\}$ gives $v^2=-2$.
These are the second and fourth roots.  Thus
$T(\MLE)=m+i\sqrt{-\delta}$ for every such sample, which proves
\eqref{eq:six-recover}.  Finally the correspondence in
Lemma~\ref{lem:six-pairs} is Galois equivariant over $L$.
The action on two-element subsets is faithful, so the assertion
about $W$ follows from Proposition~\ref{prop:small-groups}.
\end{proof}

\begin{Exa}\label{exa:six-quintic}
For $(0,1,2,3,4,6)$ take $\tau=60$.  Then $T(z)=27-60/z$ and
the finite observations become $-33,-3,7,12,17$.  We get
\[
\begin{aligned}
 g(X)&=X^5-790X^3+9660X^2-11115X-141372,\\
 W(Y)&=Y^5-4740Y^3-38640Y^2+5661360Y+94969728.
\end{aligned}
\]
Here $y_2\simeq-34.874699$ and $y_4\simeq50.665415$, giving
$\MLE\simeq2.390537+1.339048i$.
\end{Exa}

\section{The scale family with known location}
\label{sec:scale}

The specialization argument of Section~\ref{sec:specialization} also
settles the corresponding question for the one-parameter scale family
$C(0,\sigma)$, $\sigma>0$.  In this case the likelihood equation is a
single polynomial equation, and the passage from the coefficient field
to the sample field is elementary.

Throughout this section, $x_1,\ldots,x_n$ are real observations, not
necessarily distinct, and $m_0$ denotes the number of indices $j$ with
$x_j=0$.  Up to an additive constant, the log-likelihood of the sample
under $C(0,\sigma)$ is
\begin{equation}\label{eq:scale-loglik}
 \ell_0(\sigma)=n\log\sigma-\sum_{j=1}^n\log\bigl(x_j^2+\sigma^2\bigr),
 \qquad\sigma>0.
\end{equation}
Put
\begin{equation}\label{eq:scale-polynomial}
 \mathsf{P}(Y)=\prod_{j=1}^n\bigl(Y+x_j^2\bigr),\qquad
 \mathsf{Q}(Y)=n\,\mathsf{P}(Y)-2Y\,\mathsf{P}'(Y).
\end{equation}
For $0\le k\le n$, let $e_k$ denote the $k$th elementary symmetric
polynomial in $n$ variables, with $e_0=1$.

\begin{Prop}\label{prop:scale-mle}
Let $n\ge1$.
\begin{enumerate}
\item The function $\ell_0$ attains its supremum on $(0,\infty)$ if and
only if $2m_0<n$.  In this case the maximizer
$\MLEsc=\MLEsc(x_1,\ldots,x_n)$ is unique.
\item If $2m_0<n$, then $\MLEsc^{\,2}$ is the unique positive root of $\mathsf{Q}$.
\item $\mathsf{Q}(Y)=\sum_{k=0}^n(2k-n)\,e_k\bigl(x_1^2,\ldots,x_n^2\bigr)\,Y^{n-k}$.
\end{enumerate}
\end{Prop}

\begin{proof}
Put $\lambda(u)=\ell_0(e^u)$ for $u\in\R$.  Then
\[
 \lambda'(u)=n-2g(e^{2u}),\qquad
 g(t)=\sum_{j=1}^n\frac{t}{x_j^2+t},
 \qquad
 \lambda''(u)=-4\sum_{j=1}^n\frac{x_j^2e^{2u}}{(x_j^2+e^{2u})^2}.
\]
If $m_0=n$, then $\ell_0(\sigma)=-n\log\sigma$ has no maximizer, in
accordance with (1).  Let $m_0<n$.  Then $\lambda''<0$, so $\lambda$ is
strictly concave, and a strictly concave differentiable function on
$\R$ attains its supremum if and only if its derivative vanishes
somewhere, the zero of the derivative being the unique maximizer.  The
function $g$ is continuous and strictly increasing on $(0,\infty)$, with
limits $m_0$ at $0$ and $n$ at $\infty$.  Hence $\lambda'$ vanishes
somewhere if and only if $m_0<n/2$, which proves (1), and the maximizer
is $\MLEsc=e^{u_0}$ with $g(e^{2u_0})=n/2$.  For $t>0$ we have
$\mathsf{P}(t)>0$ and $\mathsf{P}'(t)/\mathsf{P}(t)=\sum_j1/(t+x_j^2)$, so that
\[
 \mathsf{Q}(t)=\mathsf{P}(t)\bigl(n-2g(t)\bigr).
\]
Thus the positive roots of $\mathsf{Q}$ are the solutions $t>0$ of $g(t)=n/2$,
and there is exactly one of them, namely $\MLEsc^{\,2}$.  This proves (2).
For (3), write $\mathsf{P}(Y)=\sum_{k=0}^ne_kY^{n-k}$ with
$e_k=e_k(x_1^2,\ldots,x_n^2)$; then $Y\mathsf{P}'(Y)=\sum_k(n-k)e_kY^{n-k}$, and
$n\mathsf{P}-2Y\mathsf{P}'=\sum_k\bigl(n-2(n-k)\bigr)e_kY^{n-k}$.
\end{proof}

For $n=1$ and $x_1\ne0$, $\MLEsc=|x_1|$; for $n=2$ and $x_1x_2\ne0$,
$\mathsf{Q}(Y)=-2Y^2+2x_1^2x_2^2$ and $\MLEsc=\sqrt{|x_1x_2|}$.

\begin{Thm}\label{thm:scale-main}
\begin{enumerate}
\item If $n\le4$, then $\MLEsc(x_1,\ldots,x_n)$ is expressible by
radicals over $\Q$ for every rational sample with $2m_0<n$.
\item If $n\ge5$, then there is a Zariski dense set of rational tuples
$\mathbf b=(b_1,\ldots,b_n)$ with nonzero coordinates such that
$\MLEsc(\mathbf b)$ is not expressible by radicals over $\Q$.
\end{enumerate}
\end{Thm}

The first assertion is immediate from Proposition~\ref{prop:scale-mle}:
for a rational sample, $\mathsf{Q}$ has rational coefficients and degree $n\le4$,
so all its roots are expressible by radicals, and $\MLEsc$ is the square
root of one of them.  The second assertion rests on the Galois group of
$\mathsf{Q}$ over the field of sample coordinates, which we now determine up to
the ambiguity between $A_n$ and $S_n$.  We need two lemmas on symmetric
polynomials.

\begin{Lem}\label{lem:elementary-irreducible}
Let $n\ge2$ and $1\le k\le n-1$.  The elementary symmetric polynomial
$e_k(r_1,\ldots,r_n)$ is irreducible in $\Q[r_1,\ldots,r_n]$.
\end{Lem}

\begin{proof}
We argue by induction on $n$.  Write $e'_i=e_i(r_1,\ldots,r_{n-1})$ for
$0\le i\le n-1$, so that
\[
 e_k(r_1,\ldots,r_n)=r_ne'_{k-1}+e'_k .
\]
This is a polynomial of degree one in $r_n$ with coefficients in the
unique factorization domain $A=\Q[r_1,\ldots,r_{n-1}]$, and
$e'_{k-1}\ne0$.  By Gauss's lemma it is irreducible in $A[r_n]$ if and
only if $e'_{k-1}$ and $e'_k$ have no common prime factor in $A$.
If $k=1$, then $e'_0=1$ and there is nothing to prove; this covers
$n=2$.  Let $n\ge3$ and $2\le k\le n-1$.  Then $1\le k-1\le n-2$, so
$e'_{k-1}$ is irreducible in $A$ by the induction hypothesis, and a
common prime factor would be an associate of $e'_{k-1}$.  Then
$e'_k=e'_{k-1}\lambda$ for some $\lambda\in A$, which is homogeneous of
degree one by comparison of degrees, say
$\lambda=\sum_{i=1}^{n-1}\lambda_ir_i$.  Fix $i$ and choose a set
$S\subseteq\{1,\ldots,n-1\}\setminus\{i\}$ with $k-2$ elements, which
is possible since $k-2\le n-3$.  The monomial $r_i^2\prod_{j\in S}r_j$
does not occur in $e'_k$, whose monomials are squarefree, whereas its
coefficient in $e'_{k-1}\lambda$ is $\lambda_i$, because the only way to
produce it is to multiply the monomial $r_i\prod_{j\in S}r_j$ of
$e'_{k-1}$ by $\lambda_ir_i$.  Hence $\lambda=0$ and $e'_k=0$, which is
false since $k\le n-1$.
\end{proof}

\begin{Lem}\label{lem:missing-coefficient}
Let $n\ge2$ and $1\le k_0\le n-1$, and let $u_k$, for $1\le k\le n$ and
$k\ne k_0$, be algebraically independent indeterminates over $\Q$.  The
Galois group of
\[
 f_0(Y)=Y^n+\sum_{\substack{1\le k\le n\\ k\ne k_0}}u_k\,Y^{n-k}
\]
over $\Q(u_k:k\ne k_0)$ is the full symmetric group on its $n$ roots.
\end{Lem}

\begin{proof}
Let $r_1,\ldots,r_n$ be indeterminates over $\Q$, put
$\sigma_k=e_k(r_1,\ldots,r_n)$, and let
\[
 \mathfrak A=\Q[r_1,\ldots,r_n]/(\sigma_{k_0}),
\]
an integral domain by Lemma~\ref{lem:elementary-irreducible}.  Let $F$
be its fraction field and $\bar r_j$ the image of $r_j$ in $F$.  The
symmetric group $S_n$ acts on $\Q[r_1,\ldots,r_n]$ by permuting the
variables; the ideal $(\sigma_{k_0})$ is stable, so the action descends
to $\mathfrak A$ and to $F$.  It is faithful on $F$: for $i\ne j$ the
polynomial $r_i-r_j$ is not divisible by the irreducible polynomial
$\sigma_{k_0}$, which is not an associate of $r_i-r_j$, so
$\bar r_i\ne\bar r_j$.  By Artin's theorem
\cite[Chapter~VI, Theorem~1.8]{Lang2002}, $F/F^{S_n}$ is a Galois
extension with group $S_n$.  The polynomial
\[
 \bar f(Y)=\prod_{j=1}^n(Y-\bar r_j)
          =Y^n+\sum_{k=1}^n(-1)^k\bar\sigma_kY^{n-k},
 \qquad \bar\sigma_{k_0}=0,
\]
has its coefficients in $F_0=\Q(\bar\sigma_k:k\ne k_0)\subseteq F^{S_n}$,
and $F=F_0(\bar r_1,\ldots,\bar r_n)$ is a splitting field of $\bar f$
over $F_0$, so $[F:F_0]\le n!$.  Since $[F:F^{S_n}]=n!$, we get
$F_0=F^{S_n}$, and $\Gal(F/F_0)=S_n$ acts on the roots of $\bar f$ by
all permutations.

The elements $\bar r_1,\ldots,\bar r_{n-1}$ are algebraically
independent over $\Q$: a nonzero polynomial in $r_1,\ldots,r_{n-1}$ is
not divisible by $\sigma_{k_0}$, which has degree one in $r_n$.  Writing
$e'_i=e_i(r_1,\ldots,r_{n-1})$ as before, $\bar r_n$ is a root of
\[
 T\,e'_{k_0-1}(\bar r_1,\ldots,\bar r_{n-1})
 +e'_{k_0}(\bar r_1,\ldots,\bar r_{n-1})\in\Q(\bar r_1,\ldots,\bar r_{n-1})[T],
\]
a nonzero polynomial because $e'_{k_0-1}(\bar r_1,\ldots,\bar r_{n-1})\ne0$
by the independence just shown.  Hence $F$ has transcendence degree
$n-1$ over $\Q$.  As $F/F_0$ is finite, $F_0$ has transcendence degree
$n-1$ as well, and its $n-1$ generators $\bar\sigma_k$, $k\ne k_0$, are
algebraically independent over $\Q$.  Therefore
$u_k\mapsto(-1)^k\bar\sigma_k$ defines an isomorphism
$\Q(u_k:k\ne k_0)\to F_0$ carrying $f_0$ to $\bar f$, and the assertion
follows.
\end{proof}

\begin{Lem}\label{lem:scale-no-root}
Let $n\ge5$, let $y_1,\ldots,y_n$ be indeterminates over $\Q$, and put
\[
 \mathsf{Q}(Y)=\sum_{k=0}^n(2k-n)\,e_k(y_1,\ldots,y_n)\,Y^{n-k}.
\]
Then $\mathsf{Q}$ has no root in $\Q(y_1,\ldots,y_n)$.
\end{Lem}

\begin{proof}
Suppose that $\theta\in\Q(y_1,\ldots,y_n)$ is a root of $\mathsf{Q}$.  Since
$-\mathsf{Q}/n$ is monic with coefficients in the unique factorization domain
$\Q[y_1,\ldots,y_n]$, the element $\theta$ is integral over this ring and
therefore belongs to it.  The polynomial $\mathsf{Q}$ is homogeneous of degree
$n$ in the $n+1$ variables $Y,y_1,\ldots,y_n$, each term
$e_kY^{n-k}$ having degree $k+(n-k)$.  Write $\theta=\theta_0+\cdots+\theta_d$
with $\theta_i$ homogeneous of degree $i$ and $\theta_d\ne0$.  If
$d\ge2$, then in
\[
 \mathsf{Q}(\theta)=-n\theta^n+\sum_{k=1}^n(2k-n)e_k\theta^{n-k}
\]
the first term has the nonzero homogeneous component $-n\theta_d^n$ of
degree $nd$, whereas $e_k\theta^{n-k}$ has degree at most
$k+(n-k)d<nd$ for $k\ge1$; this contradicts $\mathsf{Q}(\theta)=0$.  Hence
$d\le1$.  The homogeneous component of degree zero of $\mathsf{Q}(\theta)$ is
$-n\theta_0^n$, so $\theta_0=0$ and $\theta=\sum_{j=1}^nc_jy_j$ with
$c_j\in\Q$.

The identity $\mathsf{Q}(\theta)=0$ in $\Q[y_1,\ldots,y_n]$ may be specialized.
At $y=(1,0,\ldots,0)$ we have $e_1=1$ and $e_k=0$ for $k\ge2$, so
$\mathsf{Q}(Y)=Y^{n-1}\bigl(-nY+2-n\bigr)$ and $c_1\in\{0,(2-n)/n\}$; by
symmetry, $c_j\in\{0,(2-n)/n\}$ for every $j$.  At $y=(1,\ldots,1)$ we
have $\mathsf{P}(Y)=(Y+1)^n$ and
$\mathsf{Q}(Y)=n(Y+1)^n-2nY(Y+1)^{n-1}=n(Y+1)^{n-1}(1-Y)$, so
$\sum_jc_j\in\{1,-1\}$.  But $\sum_jc_j=-\kappa(n-2)/n$, where $\kappa$
is the number of nonzero $c_j$, is nonpositive; hence
$\kappa(n-2)=n$, so $n-2$ divides $n$ and therefore divides $2$, which
forces $n\le4$.
\end{proof}

\begin{Prop}\label{prop:scale-generic-group}
Let $n\ge5$, let $x_1,\ldots,x_n$ be indeterminates over $\Q$, let
$L=\Q(x_1,\ldots,x_n)$, and let $\mathsf{Q}\in L[Y]$ be the polynomial
\eqref{eq:scale-polynomial} formed with these indeterminates.  Then $\mathsf{Q}$
is irreducible over $L$, and its Galois group over $L$, as a permutation
group of its $n$ roots, is $A_n$ or $S_n$.  In particular, it is not
solvable.
\end{Prop}

\begin{proof}
Put $y_j=x_j^2$, $L_y=\Q(y_1,\ldots,y_n)$, $e_k=e_k(y_1,\ldots,y_n)$ and
$K_y=\Q(e_1,\ldots,e_n)$.  The elements $y_1,\ldots,y_n$ are
algebraically independent over $\Q$, so Lemma~\ref{lem:generic-Sn}
applies to them: $L_y/K_y$ is Galois with group $S_n$, and
$e_1,\ldots,e_n$ are algebraically independent over $\Q$.  The extension
$L/L_y$ is generated by $x_1,\ldots,x_n$, the roots of the separable
polynomial $\prod_j(X^2-y_j)$, so it is Galois; each of its
automorphisms is determined by the signs in $x_j\mapsto\pm x_j$, so
$\Gal(L/L_y)$ is abelian.  The identity in
Proposition~\ref{prop:scale-mle}(3) is a polynomial identity and remains
valid for indeterminates, so
\[
 f=-\frac1n\mathsf{Q}=Y^n+\sum_{k=1}^n\frac{n-2k}{n}\,e_k\,Y^{n-k}\in K_y[Y].
\]
Let $E$ be the splitting field of $f$ over $K_y$ and $G=\Gal(E/K_y)$,
a subgroup of the symmetric group on the $n$ roots of $f$.

\emph{The group $G$ is $S_n$.}
If $n$ is odd, the coefficients $\frac{n-2k}{n}e_k$, $1\le k\le n$, are
nonzero rational multiples of $e_1,\ldots,e_n$; hence they are
algebraically independent generators of $K_y$, and the isomorphism
$\Q(a_0,\ldots,a_{n-1})\to K_y$, $a_{n-k}\mapsto\frac{n-2k}{n}e_k$,
carries the polynomial $h$ of \eqref{eq:generic-fields} to $f$.  By
Lemma~\ref{lem:generic-Sn}, $G=S_n$.  If $n$ is even, the coefficient
of $Y^{n/2}$ vanishes, and $f$ has its coefficients in
$K_0=\Q(e_k:k\ne n/2)$, of which the $n-1$ elements $\frac{n-2k}{n}e_k$,
$k\ne n/2$, are algebraically independent generators.  By
Lemma~\ref{lem:missing-coefficient} with $k_0=n/2$, the Galois group of
$f$ over $K_0$ is $S_n$.  Let $E_0$ be the splitting field of $f$ over
$K_0$; then $E=E_0K_y$.  Since $K_y=K_0(e_{n/2})$ with $e_{n/2}$
transcendental over $K_0$, every element of $K_y$ algebraic over $K_0$
lies in $K_0$, so $E_0\cap K_y=K_0$, and the restriction isomorphism
recalled in the proof of Proposition~\ref{grp:descent} gives
$G\cong\Gal(E_0/K_0)=S_n$.

\emph{Descent to $L_y$.}
Let $H_1=\Gal(EL_y/L_y)$.  By the same restriction isomorphism,
$H_1\cong\Gal(E/E\cap L_y)$, which is a normal subgroup of $G$ because
$E\cap L_y$ is Galois over $K_y$.  If $H_1$ were trivial, then
$E\subseteq L_y$, and every root of $\mathsf{Q}$ would lie in $L_y$, contrary to
Lemma~\ref{lem:scale-no-root}.  Since $n\ge5$, the nontrivial normal
subgroups of $S_n$ are $A_n$ and $S_n$, so $H_1\supseteq A_n$.

\emph{Descent to $L$.}
Let $H_2=\Gal(EL/L)$.  Again $H_2\cong\Gal(EL_y/EL_y\cap L)$.  The field
$EL_y\cap L$ is Galois over $L_y$, being a subextension of the abelian
extension $L/L_y$, so $H_2$ is a normal subgroup of $H_1$ with
$H_1/H_2\cong\Gal(EL_y\cap L/L_y)$, a quotient of the abelian group
$\Gal(L/L_y)$.  Hence $H_2$ contains the commutator subgroup of $H_1$,
which is $A_n$ both for $H_1=S_n$ and for $H_1=A_n$, the latter being
non-abelian and simple.  Thus $H_2\in\{A_n,S_n\}$.  Finally, $EL$ is the
splitting field of $\mathsf{Q}$ over $L$, and $H_2$ is transitive on the roots of
$\mathsf{Q}$, so $\mathsf{Q}$ is irreducible over $L$, as recalled in the proof of
Theorem~\ref{thm:generic-resolvent}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:scale-main}]
Assertion (1) was proved after the statement.  For (2), let $n\ge5$
and apply Theorem~\ref{thm:hilbert} to the monic polynomial
$f=-\mathsf{Q}/n\in\Q(x_1,\ldots,x_n)[Y]$, with the $n$ parameters
$x_1,\ldots,x_n$ and the nonempty open subset
$\{x_1\cdots x_n\ne0\}$ of $\Aff^n_\Q$.  The coefficients of $f$ are
polynomials in $x_1,\ldots,x_n$, and by
Proposition~\ref{prop:scale-generic-group} $f$ is irreducible over
$\Q(x_1,\ldots,x_n)$ with Galois group $\Gamma\in\{A_n,S_n\}$.  We obtain
a Zariski dense set of rational tuples $\mathbf b$ with nonzero
coordinates for which the specialization $f_{\mathbf b}=-\mathsf{Q}_{\mathbf b}/n$
is irreducible over $\Q$ with Galois group $\Gamma$, where
$\mathsf{Q}_{\mathbf b}$ is the polynomial \eqref{eq:scale-polynomial} formed
with the sample $\mathbf b$.  For such $\mathbf b$ we have $m_0=0$, so
$\MLEsc(\mathbf b)$ exists, and $\MLEsc(\mathbf b)^2$ is a root of
$\mathsf{Q}_{\mathbf b}$ by Proposition~\ref{prop:scale-mle}.  Since $\Gamma$ is
not solvable, Lemma~\ref{lem:radical-normal-closure} shows that
$\MLEsc(\mathbf b)^2$ is not expressible by radicals over $\Q$.  A
radical tower containing $\MLEsc(\mathbf b)$ would contain its square,
so $\MLEsc(\mathbf b)$ is not expressible by radicals either.
\end{proof}

A symmetric sample has location estimate zero, and its scale estimate is
the scale estimate of half of the sample.  This gives symmetric
rational samples for the joint problem of Theorem~\ref{thm:main}.

\begin{Cor}\label{cor:symmetric-samples}
Let $n\ge5$.  There is a Zariski dense set of rational tuples
$\mathbf b=(b_1,\ldots,b_n)$ with $|b_1|,\ldots,|b_n|$ nonzero and
pairwise distinct such that the joint estimate for the symmetric sample
$(b_1,-b_1,\ldots,b_n,-b_n)$ of size $2n$ is
$\MLE=i\,\MLEsc(\mathbf b)$ and is not expressible by radicals over $\Q$.
For $2\le n\le4$ and every rational tuple $\mathbf b$ with
$|b_1|,\ldots,|b_n|$ nonzero and pairwise distinct, the joint estimate
for $(b_1,-b_1,\ldots,b_n,-b_n)$ is expressible by radicals over $\Q$.
\end{Cor}

\begin{proof}
Let $n\ge2$ and let $\mathbf b$ be a rational tuple with $|b_1|,\ldots,|b_n|$ nonzero and
pairwise distinct.  The $2n$ observations $\pm b_j$ are distinct, so the
joint estimate $(\widehat\mu,\widehat\sigma)$ exists and is unique by
\cite[Theorem~11(i)]{OkamuraOtobe2022}.  The log-likelihood
$\ell(\mu,\sigma)$ of the symmetric sample satisfies
$\ell(-\mu,\sigma)=\ell(\mu,\sigma)$, so uniqueness forces
$\widehat\mu=0$, and then $\widehat\sigma$ maximizes
$\sigma\mapsto\ell(0,\sigma)=2\ell_0(\sigma)$, where $\ell_0$ is formed
with the sample $\mathbf b$.  Hence $\widehat\sigma=\MLEsc(\mathbf b)$
and $\MLE=i\,\MLEsc(\mathbf b)$.  Since $i$ is a radical, $\MLE$ is
expressible by radicals if and only if $\MLEsc(\mathbf b)$ is.  The
tuples with nonzero and pairwise distinct absolute values form a
nonempty open subset of $\Aff^n_\Q$, so the first assertion follows
from Theorem~\ref{thm:scale-main}(2), applied inside this open subset,
and the second from Theorem~\ref{thm:scale-main}(1).
\end{proof}

\begin{Rem}\label{rem:scale-variants}
(1) Samples with zeros.  Suppose $m_0$ observations vanish and $2m_0<n$.
Put $d=n-m_0$, $\nu=n-2m_0$ and
$\widetilde{\mathsf{P}}(Y)=\prod_{x_j\ne0}(Y+x_j^2)$.  Write $e_k$ for the
elementary symmetric functions of the $d$ nonzero squared observations.
Then
\[
 \mathsf{Q}(Y)=Y^{m_0}\bigl(\nu\widetilde{\mathsf{P}}(Y)-2Y\widetilde{\mathsf{P}}'(Y)\bigr)
     =Y^{m_0}\sum_{k=0}^{d}(2k-n)e_kY^{d-k},
\]
since $\nu-2(d-k)=2k-n$.  The second factor has degree $d$, and
$\MLEsc^{\,2}$ is its unique positive root.  For $d\le4$ this gives
a formula by radicals.  Suppose $d\ge5$.  If $n$ is even, the missing
coefficient has index $k_0=n/2$, with $1\le k_0\le d-1$ since $2m_0<n$,
so Lemma~\ref{lem:missing-coefficient} applies in degree $d$.
In the proof of Lemma~\ref{lem:scale-no-root} the two specializations
now give
\[
 c_j\in\{0,-(n-2)/n\},\qquad
 \sum_{j=1}^d c_j\in\{-1,\nu/n\}.
\]
As $\nu>0$, these would force $\kappa(n-2)=n$, impossible for $n\ge5$.
The two field extensions and the specialization argument therefore
apply to the $d$ free observations, giving rational samples with exactly
$m_0$ zeros for which the estimate is not expressible by radicals.

(2) Symmetric samples of odd size.  Consider a symmetric sample
$(0,b_1,-b_1,\ldots,b_n,-b_n)$ with $n\ge1$ in which $|b_1|,\ldots,|b_n|$ are
nonzero and pairwise distinct.  The same argument as in
Corollary~\ref{cor:symmetric-samples} gives $\widehat\mu=0$, and
$\widehat\sigma^{\,2}$ is the unique positive root of
$(2n-1)\mathsf{P}(Y)-4Y\mathsf{P}'(Y)$, whose coefficients $(4k-2n-1)e_k$ are all nonzero.
Here $\mathsf{P}(Y)=\prod_{j=1}^n(Y+b_j^2)$.  For $n\le4$ this already
gives a formula by radicals.  For $n\ge5$ the $n$ coefficients below the leading term
of the monic normalization are algebraically independent over $\Q$
for indeterminate $b_j$.  The
specializations in Lemma~\ref{lem:scale-no-root} give
\[
 c_j\in\Bigl\{0,\,-\frac{2n-3}{2n+1}\Bigr\},\qquad
 \sum_{j=1}^nc_j\in\Bigl\{-1,\,\frac{2n-1}{2n+1}\Bigr\},
\]
which would imply that $2n-3$ divides $2n+1$, impossible for $n\ge5$.
Thus the argument of Proposition~\ref{prop:scale-generic-group} and
Hilbert specialization apply here too.  Combining the odd and even
cases, for symmetric rational samples
with distinct observations, the joint estimate is expressible by
radicals for sample sizes from $3$ through $9$, and for every sample
size at least $10$ there are symmetric rational samples for which it is
not.  For $(-2,-1,0,1,2)$ the scale equation reduces to
$5\widehat\sigma^4+5\widehat\sigma^2-12=0$, giving the estimate
in \cite[Remark~20]{OkamuraOtobe2022}.

(3) At a separable specialization of a monic polynomial with regular
coefficients the specialized group embeds in the generic group, as in
the proof of Proposition~\ref{prop:small-groups} over a localized
polynomial ring.  For the integer samples
\begin{gather*}
 (-19,-12,21,-20,-30),\qquad (-27,16,23,13,30,-29),\\
 (-29,-56,36,-55,-50,30,59),\qquad (10,6,-35,-52,-45,-41,-3,-39),
\end{gather*}
the following primes give squarefree reductions of $\mathsf{Q}_{\mathbf b}$
with the indicated factor degrees.  The columns headed by $n$ and
$1,n-1$ list primes for those patterns.
\[
 \begin{array}{c|cc|cc}
 \text{Size}& n & 1,n-1 & \text{Third prime} & \text{Degrees}\\ \hline
 5&29&13&41&1,1,1,2\\
 6&37&17&283&1,1,1,1,2\\
 7&71&73&127&1,1,1,1,1,2\\
 8&67&137&43&1,2,5
 \end{array}
\]
The first two patterns imply double transitivity.  The last gives
a transposition, after taking the fifth power for $n=8$.  Thus the
group in Proposition~\ref{prop:scale-generic-group} is $S_n$ for
$5\le n\le8$.

(4) For $k_0\le n-2$, Lemma~\ref{lem:missing-coefficient} also follows
from Osada's result \cite{Osada1987} that $Y^n-Y-1$ has Galois group
$S_n$ over $\Q$.  This polynomial is a separable specialization of
$f_0$.  For $k_0=n-1$ and $n\ge3$ one may use its monic reciprocal
$Y^n+Y^{n-1}-1$ instead.  For $n=2$ use $Y^2-2$.
\end{Rem}

\begin{Rem}[Known scale]\label{rem:location}
With scale fixed at one, even three observations can give a location
estimate that is not expressible by radicals.  For $(0,1,3)$, clearing
the positive denominators in the likelihood equation gives
\[
 3X^5-20X^4+50X^3-60X^2+44X-16=0 .
\]
Modulo $17$ the polynomial is relatively prime to $X^{17^2}-X$,
hence irreducible.  Modulo $67$ it factors as
\[
 3(X^2+28X+21)(X^3+10X^2+6X+4),
\]
and neither factor has a root.  The Galois group therefore contains
a $5$-cycle and an element of type $(2,3)$ whose cube is a
transposition.  These generate $S_5$ as in the proof of
Proposition~\ref{prop:small-groups}.  The likelihood tends to zero at both ends of
the real line, so every global maximizer is a root of this quintic
and Lemma~\ref{lem:radical-normal-closure} applies.
\end{Rem}

\section{The wrapped Cauchy family on the circle}
\label{sec:circle}

The Cauchy family on the line and the wrapped, or circular, Cauchy
family on the unit circle are related by a M\"obius transformation,
and maximum likelihood estimation is equivariant under this
transformation \cite{McCullagh1992,McCullagh1996,KatoMcCullagh2020}.
We record what Theorems~\ref{thm:main} and~\ref{thm:scale-main} say on
the circle.  Put
\[
 S^1=\{w\in\C:|w|=1\},\qquad
 \Disk=\{\phi\in\C:|\phi|<1\},\qquad
 S^1(\Q)=S^1\cap\Q(i),
\]
so that $S^1(\Q)$, the set of points of the unit circle with rational
coordinates, is a subgroup of $S^1$.  For Zariski density we regard
$S^1$ as the conic $a^2+b^2=1$ over $\Q$.  The wrapped Cauchy distribution
with parameter $\phi\in\Disk$ has density
\begin{equation}\label{eq:wrapped-density}
 f^{*}(w;\phi)=\frac1{2\pi}\,\frac{1-|\phi|^2}{|w-\phi|^2},
 \qquad w\in S^1,
\end{equation}
with respect to arc length \cite[Section~1.3]{McCullagh1996},
\cite[Section~2]{KatoMcCullagh2020}.  For $\phi\ne0$ the mean direction
is $\phi/|\phi|$ and the concentration is $|\phi|$.  The value
$\phi=0$ gives the uniform distribution.  For observations $w_1,\ldots,w_n\in S^1$, put
\begin{equation}\label{eq:wrapped-loglik}
 \ell^{*}(\phi)=n\log\bigl(1-|\phi|^2\bigr)-\sum_{j=1}^n\log|w_j-\phi|^2,
 \qquad\phi\in\Disk,
\end{equation}
and let $\widehat\phi=\widehat\phi(w_1,\ldots,w_n)$ denote the
maximizer of $\ell^{*}$ on $\Disk$ whenever this maximizer exists and
is unique.  For $u\in S^1$ we have $f^{*}(uw;u\phi)=f^{*}(w;\phi)$, so
that
\begin{equation}\label{eq:rotation-equivariance}
 \widehat\phi(uw_1,\ldots,uw_n)=u\,\widehat\phi(w_1,\ldots,w_n),
\end{equation}
either side existing if and only if the other does.

Let
\begin{equation}\label{eq:stereographic}
 \Ster(w)=\frac{w+i}{1+iw},\qquad
 \Ster^{-1}(\theta)=\frac{\theta-i}{1-i\theta}.
\end{equation}
For $w\in S^1$ with $w\ne i$ one finds
$\Ster(w)=\operatorname{Re}w/(1-\operatorname{Im}w)\in\R$, and for
$x\in\R$,
\begin{equation}\label{eq:stereographic-inverse}
 \Ster^{-1}(x)=\frac{2x+i(x^2-1)}{1+x^2}\in S^1 .
\end{equation}
Thus $\Ster$ restricts to a bijection from $S^1\setminus\{i\}$ onto
$\R$, and from $S^1(\Q)\setminus\{i\}$ onto $\Q$.  Moreover
\begin{equation}\label{eq:stereographic-imaginary}
 \operatorname{Im}\Ster(\phi)=\frac{1-|\phi|^2}{|1+i\phi|^2},
 \qquad \phi\in\C\setminus\{i\},
\end{equation}
so $\Ster$ maps $\Disk$ bijectively onto $\HH$.  This is the
stereographic projection of \cite[Section~3]{KatoMcCullagh2020} in the
case $d=1$; the map $Y\mapsto(1+iY)/(1-iY)$ of
\cite[Section~1.3]{McCullagh1996} is $i\,\Ster^{-1}$.
For the correspondence between the two estimates under a M\"obius
transformation, see also \cite[Section~3.2]{OkamuraOtobe2022}.

\begin{Lem}\label{lem:circle-correspondence}
Let $w_1,\ldots,w_n\in S^1\setminus\{i\}$, put $x_j=\Ster(w_j)\in\R$,
and let $\ell(\theta)=\ell(\mu,\sigma)$, $\theta=\mu+i\sigma\in\HH$, be
the Cauchy log-likelihood of $x_1,\ldots,x_n$ from the proof of
Lemma~\ref{lem:likelihood-cycle}.
\begin{enumerate}
\item For $w\in S^1\setminus\{i\}$ and $\phi\in\Disk$,
\[
 f^{*}(w;\phi)=\frac{2}{|1+iw|^2}\,
 f\bigl(\Ster(w);\operatorname{Re}\Ster(\phi),\operatorname{Im}\Ster(\phi)\bigr).
\]
\item The function $\phi\mapsto\ell^{*}(\phi)-\ell(\Ster(\phi))$ is
constant on $\Disk$.
\item $\ell^{*}$ has a unique maximizer on $\Disk$ if and only if $\ell$
has a unique maximizer on $\HH$, and in that case
$\widehat\phi(w_1,\ldots,w_n)=\Ster^{-1}\bigl(\MLE(x_1,\ldots,x_n)\bigr)$.
\end{enumerate}
\end{Lem}

\begin{proof}
For $a,b\in\C$ with $1+ia\ne0$ and $1+ib\ne0$, a direct computation
gives
\begin{equation}\label{eq:mobius-difference}
 \Ster(a)-\Ster(b)=\frac{2(a-b)}{(1+ia)(1+ib)}.
\end{equation}
Let $w\in S^1\setminus\{i\}$, $\phi\in\Disk$, $x=\Ster(w)\in\R$ and
$\theta=\Ster(\phi)=\mu+i\sigma$.  Then $|x-\theta|^2=(x-\mu)^2+\sigma^2$,
so by \eqref{eq:density}, \eqref{eq:mobius-difference} and
\eqref{eq:stereographic-imaginary},
\[
 f(x;\mu,\sigma)=\frac{\sigma}{\pi|x-\theta|^2}
 =\frac{1-|\phi|^2}{\pi|1+i\phi|^2}\cdot
   \frac{|1+iw|^2|1+i\phi|^2}{4|w-\phi|^2}
 =\frac{|1+iw|^2}{2}\,f^{*}(w;\phi),
\]
which is (1).  The log-likelihoods in the statement omit the
normalizing constants $-n\log(2\pi)$ and $-n\log\pi$, respectively.
Thus (1) gives
\[
 \ell^*(\phi)-\ell(\Ster(\phi))
      =\sum_{j=1}^n\log\frac{4}{|1+iw_j|^2}.
\]
Assertion (3) follows from (2), because $\Ster$ is a bijection from
$\Disk$ onto $\HH$.
\end{proof}

Since $\Ster$ and $\Ster^{-1}$ are rational functions with coefficients
in $\Q(i)$, and $i$ is a radical, a complex number $\alpha\ne i$ is
expressible by radicals over $\Q$ if and only if $\Ster(\alpha)$ is: if
$\alpha$ lies in the top field $F_r$ of a radical tower, then
$\Ster(\alpha)$ lies in $F_r(i)$, which is the top field of the tower
extended by $\beta_{r+1}=i$, and conversely.  The same applies to
multiplication by an element of $S^1(\Q)\subseteq\Q(i)$.

\begin{Thm}\label{thm:circle-main}
\begin{enumerate}
\item Let $n\in\{3,4\}$ and let $w_1,\ldots,w_n\in S^1(\Q)$ be
distinct.  Then $\widehat\phi(w_1,\ldots,w_n)$ exists and is
expressible by radicals over $\Q$.
\item Let $n\ge5$.  There are distinct $w_1,\ldots,w_n\in S^1(\Q)$ such
that $\widehat\phi(w_1,\ldots,w_n)$ exists and is not expressible by
radicals over $\Q$.  The set of such samples is Zariski dense in
$(S^1)^n$.
\end{enumerate}
\end{Thm}

\begin{proof}
(1) The group $S^1(\Q)$ is infinite, since it contains $\Ster^{-1}(\Q)$,
and the sample is finite; choose $u\in S^1(\Q)$ with $uw_j\ne i$ for all
$j$.  The numbers $x_j=\Ster(uw_j)$ are rational and distinct.  For
$n\in\{3,4\}$ and distinct observations, the estimate
$\MLE(x_1,\ldots,x_n)$ exists and is given by the formulas of
\cite{Ferguson1978} and \cite[Section~2.1]{McCullagh1996}, which
involve only field operations and square roots; hence it is expressible
by radicals.  By Lemma~\ref{lem:circle-correspondence}(3),
$\widehat\phi(uw_1,\ldots,uw_n)=\Ster^{-1}(\MLE(x_1,\ldots,x_n))$ exists
and is expressible by radicals, and by \eqref{eq:rotation-equivariance}
so is $\widehat\phi(w_1,\ldots,w_n)=\bar u\,\widehat\phi(uw_1,\ldots,uw_n)$.

(2) By Theorem~\ref{thm:main} there is a Zariski
dense set $Z\subseteq\Q^n$ of tuples $\mathbf b$ with distinct
coordinates such that $\MLE(\mathbf b)$ exists and is not expressible
by radicals.  For $\mathbf b\in Z$ put $w_j=\Ster^{-1}(b_j)$; these are
distinct points of $S^1(\Q)\setminus\{i\}$ with $\Ster(w_j)=b_j$.  By
Lemma~\ref{lem:circle-correspondence}(3),
$\widehat\phi(w_1,\ldots,w_n)=\Ster^{-1}(\MLE(\mathbf b))$ exists, and
it is not expressible by radicals, since otherwise
$\MLE(\mathbf b)=\Ster(\widehat\phi)$ would be.  Finally,
\eqref{eq:stereographic-inverse} and the formula
$\Ster(w)=\operatorname{Re}w/(1-\operatorname{Im}w)$ show that
$\Ster^{-1}$ is an isomorphism of the open subvariety
$\{x^2+1\ne0\}$ of $\Aff^1_\Q$ onto the open subvariety
$S^1\setminus\{i\}$ of the conic $S^1$.  The set $Z$ is Zariski dense in
the dense open subset $\{x^2+1\ne0\}^n$ of $\Aff^n_\Q$, so its image
under $\Ster^{-1}$, applied coordinatewise, is Zariski dense in
$(S^1\setminus\{i\})^n$, hence in $(S^1)^n$.
\end{proof}

The one-parameter subfamily with parameter on the diameter through
$\pm i$ consists of the distributions symmetric about that diameter.
We write its parameter as $\phi=i\rho$ with $-1<\rho<1$; the mean
direction is $i$ for $\rho>0$ and $-i$ for $\rho<0$.  Since
\begin{equation}\label{eq:axis-correspondence}
 \Ster(i\rho)=i\,\frac{1+\rho}{1-\rho},
\end{equation}
this subfamily corresponds to the scale family of
Section~\ref{sec:scale}.

\begin{Thm}\label{thm:circle-scale}
Let $w_1,\ldots,w_n\in S^1\setminus\{i\}$, let $m_0$ be the number of
indices $j$ with $w_j=-i$, and put $x_j=\Ster(w_j)$.
\begin{enumerate}
\item The function $\rho\mapsto\ell^{*}(i\rho)$ attains its supremum on
$(-1,1)$ if and only if $2m_0<n$.  The maximizer $\widehat\rho$ is then
unique, and
\[
 \widehat\rho=\frac{\MLEsc-1}{\MLEsc+1},
\]
where $\MLEsc=\MLEsc(x_1,\ldots,x_n)$ is the estimate of
Proposition~\ref{prop:scale-mle}.
\item If $n\le4$ and $w_1,\ldots,w_n\in S^1(\Q)$ with $2m_0<n$, then
$\widehat\rho$ is expressible by radicals over $\Q$.
\item If $n\ge5$, there are $w_1,\ldots,w_n\in S^1(\Q)\setminus\{i,-i\}$
for which $\widehat\rho$ is not expressible by radicals over $\Q$, and
the set of such samples is Zariski dense in $(S^1)^n$.
\end{enumerate}
\end{Thm}

\begin{proof}
The map $\rho\mapsto\sigma=(1+\rho)/(1-\rho)$ is an increasing bijection
from $(-1,1)$ onto $(0,\infty)$ with inverse
$\sigma\mapsto(\sigma-1)/(\sigma+1)$.  By
Lemma~\ref{lem:circle-correspondence}(2) and
\eqref{eq:axis-correspondence}, $\ell^{*}(i\rho)-\ell(i\sigma)$ is
constant, and $\ell(i\sigma)=\ell(0,\sigma)$ is the function $\ell_0$
of \eqref{eq:scale-loglik} formed with $x_1,\ldots,x_n$.  Since
$x_j=0$ if and only if $w_j=-i$, assertion (1) follows from
Proposition~\ref{prop:scale-mle}.  For (2), the $x_j$ are rational, so
$\MLEsc$ is expressible by radicals by Theorem~\ref{thm:scale-main}(1),
and $\widehat\rho$ is a rational function of $\MLEsc$ with rational
coefficients.  For (3), Theorem~\ref{thm:scale-main}(2) gives a Zariski
dense set of rational tuples $\mathbf b$ with nonzero coordinates such
that $\MLEsc(\mathbf b)$ is not expressible by radicals.  Put
$w_j=\Ster^{-1}(b_j)$; then $w_j\in S^1(\Q)\setminus\{i,-i\}$, because
$b_j\ne0$, and $\widehat\rho=(\MLEsc(\mathbf b)-1)/(\MLEsc(\mathbf b)+1)$
is not expressible by radicals, since otherwise
$\MLEsc(\mathbf b)=(1+\widehat\rho)/(1-\widehat\rho)$ would be.  The
density assertion is proved as in Theorem~\ref{thm:circle-main}.
\end{proof}

\begin{Rem}\label{rem:circle-variants}
(1) By \eqref{eq:rotation-equivariance}, Theorem~\ref{thm:circle-scale}
holds for the subfamily with parameter on any diameter whose endpoints
lie in $S^1(\Q)$, after multiplying the observations by the appropriate
element of $S^1(\Q)$.

(2) For direction $\mu$ and concentration $r$ as in
\cite[equation~(1.1)]{KatoMcCullagh2020}, we write $\phi=r\mu$.
The diameter of Theorem~\ref{thm:circle-scale} combines the directions
$i$ and $-i$.  Under the assumptions of that theorem with $2m_0<n$,
the concentration estimate for known direction $i$ is
$\max(\widehat\rho,0)$.  Indeed the log-likelihood is strictly
concave in $\log((1+\rho)/(1-\rho))$ by the proof of
Proposition~\ref{prop:scale-mle}.  If $2m_0\ge n$, it decreases on
$0\le\rho<1$ and the constrained estimate is zero.

The density conclusion of Theorem~\ref{thm:circle-scale}(3) persists
for the known direction $i$.  We have
$f^*(-w;i\rho)=f^*(w;-i\rho)$, so negating the sample reverses
the sign of the diameter estimate.  Let $Z_+$ consist of the samples
in (3) with $\widehat\rho>0$.  Then $Z_+\cup(-Z_+)$ is dense since
a non-radical estimate cannot be zero.  The variety $(S^1)^n$ is
irreducible by stereographic projection.  Hence one of the two sets
is dense, and negation shows that both are dense.

(3) Consider distinct observations in $S^1(\Q)$, at least three in
number, invariant as a set under reflection $w\mapsto-\bar w$.
Uniqueness and reflection symmetry put the joint estimate on the
imaginary diameter.  If $i$ is absent, projection gives a sample
symmetric about zero, so Corollary~\ref{cor:symmetric-samples} and
Remark~\ref{rem:scale-variants}(2) apply.  If $i$ occurs but $-i$
does not, first multiply the sample by $-1$.

If both $i$ and $-i$ occur, their contributions to $\ell^*(i\rho)$
cancel, since $|i-i\rho|^2|-i-i\rho|^2=(1-\rho^2)^2$.
Each remaining pair $\{w,-\bar w\}$ contributes twice the term of
either representative.  For a sample of size $2k+2\le9$ this reduces
the problem to Theorem~\ref{thm:circle-scale}(2) with $k\le3$
representatives.  Thus the joint estimate is expressible by radicals
for every such symmetric sample of size between $3$ and $9$.  For each
size at least $10$, projecting symmetric rational examples from the
line back to the circle gives examples for which it is not.
\end{Rem}

\section{Relation to the likelihood polynomial}
\label{sec:comparison}

For $n\ge5$, the polynomial $R_n$ in
\cite[Section~4, p.~2583]{OkamuraOtobe2022} is
obtained by removing the fixed points of $q_h$ from the numerator of
$z-q_h^2(z)$.  Up to normalization of the leading coefficient, it is the
polynomial $\Psi$ of Lemma~\ref{geom:good-open}.  On the good parameter
set used here, its degree is
\[
 (n-1)(n-2)=2N,
\]
and its roots are the individual exact two-periodic points.  The proof
of Proposition~\ref{geom:double-transitivity} shows that $\Psi$ is
irreducible over the coefficient field $K$.  The resolvent $B_n$
records the $N$ unordered pairs formed by these points.  For $n=5$,
Theorem~\ref{thm:five-sextic} gives an explicit instance of this
passage from points to pairs in transformed coordinates.  For $n=6$, Lemma~\ref{lem:six-pairs} labels the pairs by quadratic
divisors of a quintic.  For $n\ge7$ the argument in
Section~\ref{grp:section} carries the action on pairs
over to the sample field $L$.

The criterion in \cite[Theorem~17]{OkamuraOtobe2022} requires a
rational sample for which $R_n$ is irreducible over $\Q$ and has
non-solvable Galois group.  We apply the same argument to the cycle
resolvent, whose degree is half that of $R_n$ on the good parameter
set.  This suffices because \eqref{eq:mle-resolvent-coordinate}
gives a root of the specialized resolvent in $\Q(\MLE)$.  In
particular, the proof of Theorem~\ref{thm:main} does not require
irreducibility of $R_n$ over the sample field.

We can now determine the kernel of the action on cycles.
For background on the Galois theory of periodic orbits, see
\cite{VivaldiHatjispyros1992,MortonPatel1994}.

\begin{Prop}\label{prop:wreath}
Let $n\ge5$ and write $G_L=\Gal(EL/L)$.  Over the rational function
field $L=\Q(x_1,\ldots,x_n)$ the point polynomial $\Psi$ is irreducible,
and in its action on the $2N$ points its Galois group is
\[
 \Gal(\Psi/L)=(C_2)^N\rtimes G_L ,
\]
where $G_L$ permutes the $N$ factors through its action on the cycles.
\end{Prop}

\begin{proof}
An automorphism commutes with $q_h$, so it permutes the pairs and
may exchange the two points within each pair.  Its image on the pairs
is $G_L$, since their sums and products generate $EL$ over $L$.
Embed $L$ in $\R$ by choosing algebraically independent real sample
coordinates, and take the splitting field inside $\C$.
By Lemma~\ref{lem:real-count}, complex conjugation fixes every point
except the two in the MLE cycle, which it exchanges.  By transitivity
of $G_L$ from Proposition~\ref{prop:sample-group}, conjugation by
lifts of its elements gives the exchange in each individual pair.
These exchanges generate $(C_2)^N$.  The full inverse image of $G_L$
in the group preserving the partition into pairs is thus attained,
and the action on points is transitive.
\end{proof}

The same argument applies over $\Q$ to any rational sample in the
open set of Lemma~\ref{geom:good-open} whose cycle group is transitive.
For instance, the samples of Proposition~\ref{prop:small-groups} have
point groups of orders $2^6\cdot 6!=46\,080$ and $2^{10}\cdot 5!$ for
$n=5,6$, respectively.  For $n=5$ this agrees with the order reported
in \cite[Remark~19(ii)]{OkamuraOtobe2022} for the different sample
$(-3,-1,2,3,4)$.  This use of complex conjugation concerns
the arithmetic group.  The assertion over complex constants in
Theorem~\ref{thm:generic-resolvent} concerns the action on cycles.

For $n\ge9$, determining the cycle group explicitly and finding a
uniform sequence of rational samples with a verifiable Galois
obstruction remain natural questions.

The spherical Cauchy family on $S^d$ with $d\ge2$ is the next case.
As discussed in \cite[Sections~3, 4.2 and~6]{KatoMcCullagh2020},
stereographic projection relates its maximum likelihood estimate
to that of a $d$-variate $t$-distribution with $d$ degrees of freedom.
Those authors gave closed forms for $n\le3$.
The likelihood equations are
then a polynomial system in $d+1$ unknowns rather than a two-cycle
condition for a rational map in one variable, and the present method
does not apply directly.  Whether the analogue of
Theorem~\ref{thm:circle-main} holds for $d\ge2$ is open.\\

\noindent{\bf Use of generative AI} \ This manuscript was prepared by using OpenAI's ChatGPT 6.3 Astra and Anthropic's Claude Fable 5.2.  
The author takes full responsibility for the content and integrity of the publication. \\

\end{document}